\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,mathrsfs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem,graphicx,needspace}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Witten’s conjecture relating Donaldson and Seiberg–Witten invariants},pdfauthor={Qiyuan Gu}}
\usepackage[figure]{hypcap}
\usepackage[nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\Crefname{definition}{Definition}{Definitions}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{section}{Section}{Sections}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\s}{\mathfrak s}
\newcommand{\U}{\mathscr U}
\newcommand{\Dseries}{\mathcal D}
\newcommand{\LD}{\mathscr L}
\newcommand{\op}{\mathfrak D}
\newcommand{\SW}{\mathrm{SW}}
\newcommand{\Spinc}{\mathrm{Spin}^c}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\newcommand{\id}{\mathrm{id}}
\newcommand{\frsu}{\mathfrak{su}}
\newcommand{\SymX}[1]{\Sym^{#1}X}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\Tor}{Tor}
\newcommand{\oM}{\overline{\mathcal M}}
\newcommand{\cS}{\mathcal S}
\title{Witten’s conjecture relating\\Donaldson and Seiberg–Witten invariants}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that every closed, connected, oriented smooth four-manifold with $b_1=0$ and odd $b^+\geq3$ has Donaldson simple type and satisfies Witten's formula. We compute the contribution of an abelian monopole with $\ell$ ideal instantons by subtracting the products associated to proper partitions of the $\ell$ points. The difference is supported on the small diagonal, where a family of four-spheres determines its characteristic classes. This calculation also proves the superconformal simple type conjecture for $b_1=0$. We also construct four-manifolds with fundamental group $\Z/3$ on which all Donaldson invariants vanish and exactly four Seiberg--Witten invariants are nonzero. They violate the lower bound proposed by Mari\~no, Moore and Peradze for the number of integral basic classes up to sign.
\end{abstract}

\section{Introduction}

Donaldson invariants count instantons subject to incidence conditions. On a four-manifold of simple type, finitely many cohomology classes and rational coefficients determine these counts in all degrees by the structure theorem of Kronheimer and Mrowka~\cite[Theorem~1.7]{KM}. The same classes bound the genera of embedded surfaces. In 1994 Witten~\cite[(2.14), (2.17)]{W} used the low energy description of twisted $N=2$ Yang--Mills theory to predict both the classes and the coefficients from the abelian monopole equations. We prove the point relation defining simple type together with Witten's formula.

Let $X$ be a closed, connected, oriented smooth four-manifold with $b_1(X)=0$ and odd $b^+(X)\geq3$. Fix a homology orientation and write
\[
 q=\chi_h(X)=\frac{\chi(X)+\sigma(X)}4,\qquad
 s_X=2\chi(X)+3\sigma(X),\qquad c=c(X)=q-s_X .
\]
Let $x$ be the point class and $Q_X$ the intersection form. We write $Q(h)=Q_X(h,h)$, $Kh=\pair K h$ and $K_{\s}=c_1(\det\s)$ for a $\Spinc$ structure $\s$ on $X$. We use the Donaldson invariants of~\cite{KM} and the signs of~\cite[(1.2)]{FLW}. For $w\in H^2(X;\Z)$ and a characteristic class $K$, that is, an integral lift of $w_2(TX)$, let
\[
 \epsilon(w,K)=(-1)^{(w^2+wK)/2}.
\]

\begin{theorem}\label{main}
For every such $X$ and every $w\in H^2(X;\Z)$,
\[
 D_X^w(x^2z)=4D_X^w(z)
\]
for all $z\in\Sym(H_0(X;\R)\oplus H_2(X;\R))$. For $h\in H_2(X;\R)$ one has
\begin{equation}\label{witten}
 \Dseries_X^w(h):=D_X^w\big((1+x/2)e^h\big)
 =2^{2-c}e^{Q(h)/2}
 \sum_{\s\in\Spinc(X)}
 \epsilon(w,K_{\s})\,\SW_X(\s)e^{K_{\s}h}.
\end{equation}
\end{theorem}

The sum in \eqref{witten} counts structures separately. Determinants differing by torsion give the same exponential. For $\bar K$ the real image of $K$ and $a\in H^2(X;\R)$ put
\[
 B(X)=\{K_{\s}:\SW_X(\s)\ne0\},\qquad
 A_X(a)=\sum_{\bar K_{\s}=a}\SW_X(\s).
\]
Thus $B(X)$ consists of the integral Seiberg--Witten basic classes~\cite[(2.1)]{FLsc}. We regard the Kronheimer--Mrowka basic classes as linear forms on $H_2(X;\R)$, namely the exponents with nonzero coefficient in $e^{-Q/2}\Dseries_X^w$.

\begin{theorem}\label{support}
For every $w\in H^2(X;\Z)$ the set of Kronheimer--Mrowka basic classes is
\begin{equation}\label{collect}
 B_{\R}(X)=\left\{\,a\in H^2(X;\R): A_X(a)\ne0\,\right\}.
\end{equation}
For each such $w$, $D_X^w$ vanishes identically if and only if $B_{\R}(X)$ is empty. Every $K\in B(X)$ satisfies the adjunction inequality
\[
  2g(\Sigma)-2\geq [\Sigma]^2+|K[\Sigma]|
\]
for every closed connected oriented smoothly embedded surface $\Sigma\subset X$ of nonnegative square and nontorsion class. If $H^2(X;\Z)$ is torsion free, $B(X)$ maps bijectively to $B_{\R}(X)$.

There is a smooth projective surface with a nonzero real class $a$ over which $B(X)$ contains exactly one class but $A_X(a)=0$, while $B_{\R}(X)\ne\varnothing$.
\end{theorem}

The distinction between integral classes and real exponents affects a bound of Mari\~no, Moore and Peradze~\cite[Theorem~8.1.1]{MMP}. For a characteristic $w$ and $j\geq0$ let
\[
 M_j(h)=\sum_{\s}\epsilon(w,K_{\s})\SW_X(\s)(K_{\s}h)^j .
\]
In~\cite[(6.8)--(6.9)]{MMP} the corresponding variables are $2\lambda=K_{\s}$ and $2\lambda_0=w$. Polarization of $M_j$ gives the multilinear form there.

\begin{corollary}\label[corollary]{superconformal}
Every $X$ as in \Cref{main} has superconformal simple type. More precisely, for every characteristic $w$,
\[
 M_j(h)=0\qquad (0\leq j\leq c-4,\ h\in H_2(X;\R)).
\]
If $B_{\R}(X)\ne\varnothing$, then
\[
 |B(X)/\{\pm1\}|\ \geq\ |B_{\R}(X)/\{\pm1\}|\ \geq\ \lfloor c/2\rfloor .
\]
\end{corollary}

This proves the $b_1=0$ case of~\cite[Conjecture~7.8.1]{MMP}. Indeed, for $b_1=0$ and even $b^+>1$ the expected Seiberg--Witten dimension is odd and there are no degree-one insertions. The bound, however, can fail if one assumes only $B(X)\ne\varnothing$.

\begin{theorem}\label{torsionfamily}
For every even integer $q\geq6$ there is a closed, connected, oriented smooth four-manifold $X_q$ with
\[
 \pi_1(X_q)=\Z/3,\qquad b^+(X_q)=2q-1,\qquad
 \chi_h(X_q)=q,\qquad s_{X_q}=0 .
\]
Exactly four $\Spinc$ structures on $X_q$ have nonzero Seiberg--Witten invariant, each of absolute value $3^{q/2-1}$. Their four distinct determinant classes form two opposite pairs. All Donaldson invariants vanish,
\[
 D_{X_q}^w\equiv0\qquad\text{for every }w\in H^2(X_q;\Z).
\]
Consequently $|B(X_q)/\{\pm1\}|=2<\lfloor c(X_q)/2\rfloor$.
\end{theorem}

Even without two-torsion the integral bound can thus fail. In \Cref{sec:torsionfamily} we glue an elliptic fiber complement along a three-torus. The fiber acquires order three, while a second two-torus in the same boundary pairs nontrivially with a real class, allowing us to apply the gluing formula.

For projective surfaces in the range of \Cref{main}, G\"ottsche, Nakajima and Yoshioka~\cite[\S\S4 and 8]{GNY} proved Witten's formula and superconformal simple type using Mochizuki's formula and instanton counting. On a smooth four-manifold the monopole cobordism proposed by Pidstrigach and Tyurin~\cite{PT} relates the two moduli problems by a circle action. One fixed locus consists of instantons, the other of abelian monopoles. Feehan and Leness computed the links at the top level and at the first bubbling level~\cite{FLlinksI,FLlinksII,FLone}. For an account of the construction see~\cite{FLsurvey}. Their general formula~\cite{FLbook} requires a local gluing map and obstruction sections near each ideal stratum~\cite[Hypothesis~7.8.1]{FLbook}. Under this hypothesis they derived superconformal simple type and Witten's formula for manifolds of Seiberg--Witten simple type~\cite{FLsc,FLW}. He, Li and Wang~\cite[Theorem~1.2 and Corollary~1.3]{HLW} proved Seiberg--Witten simple type for all closed oriented four-manifolds with $b^+>1$.

The difficulty in computing a link at level $\ell$ is that the ideal points can collide. A product of local calculations at distinct points does not by itself give a class on the symmetric product. Even in disjoint balls the fields satisfy a common equation on the exterior. We work with intersection numbers on the free circle quotient. Fixing the abelian solution, we make the exterior linearization invertible by adding sources and constraints away from the points. Rotating the boundary values of separated groups of points into orthogonal copies of this linear problem then splits the equations.

For a set $S$ of labels let $I_S$ denote the resulting series of link pairings, with the ideal cycle constrained to the positions indexed by $S$. The key assertion, \Cref{local}, is that
\[
 \sum_{\pi}(-1)^{|\pi|-1}(|\pi|-1)!\prod_{S\in\pi} I_S
\]
is the pushforward of a universal characteristic class from the small diagonal. The sum runs over partitions $\pi$ of the labels. When the points split into separated groups, the rotated equations depend only on the restriction of $\pi$ to each group. The three partitions in \Cref{fig:meet} thus give the same local problem, and the coefficients $-1,-1,2$ sum to zero.

\begin{figure}[htbp]
\centering
\includegraphics{partition-meet.pdf}
\caption{The dashed circles enclose separated groups. The solid edges join marks in each block of $\pi$. Deleting the edges between groups leaves the same three blocks.}
\label{fig:meet}
\end{figure}

Near the diagonal we replace the exterior by the complement of a ball in the one-point compactification of a tangent space. This family of four-spheres gives the universal class. Since each block supplies at most one factor of $Q(h)$, only the partition into singletons contributes to $Q(h)^\ell$ after M\"obius inversion. We compute its coefficient from the Dirac cokernel of one instanton on the sphere.

\Cref{sec:algebra} reduces the two simple type assertions and \eqref{witten} to two polynomial identities. \Cref{sec:ends,sec:global} express the fixed set contributions as link pairings. After stabilization in \Cref{sec:stabilize}, we compare boundary value problems on disjoint balls in \Cref{sec:balls,sec:regular}. \Cref{sec:diagonal} proves \Cref{local}, and \Cref{sec:evaluate} gives the polynomial identities. The last two sections determine the support, prove the counting bound and construct the examples of \Cref{torsionfamily}.

\section{The polynomial identities and the Donaldson series}\label{sec:algebra}

At the dimension of the instanton moduli space the link formula gives a Donaldson invariant. Above that dimension it gives a relation among abelian contributions alone.

We have $K_{\s}^2=s_X$ whenever $\SW_X(\s)\ne0$ by~\cite[Corollary~1.3]{HLW}. Conjugation multiplies $\SW_X(\s)$ by $(-1)^q$ and, for characteristic $w$, its signed coefficient by $(-1)^c$. This gives the parity relation~\cite[Lemma~6.2]{FLsc}
\begin{equation}\label{par}
 M_j=0\quad\text{if }j\not\equiv c\bmod 2.
\end{equation}

In the next proposition $X$ is a blowup at one or more points and $w$ is characteristic. Thus $w$ pairs oddly with an exceptional sphere. The second identity uses an even class $\Lambda=2\lambda_0$ with $\Lambda^2\in8\Z$. Since $\lambda_0^2$ is even, $\lambda_0 K_{\s}$ is even for every $\s$.

\begin{proposition}\label[proposition]{poly}
Suppose $c\geq 5$. The following identities hold for all $h\in H_2(X;\R)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{over} Put $\delta=4q+c-10$ and $\ell=2q-3$. For every integer $m$ with $0\le 2m\le c-4$ there are rational numbers $A_k$, depending only on $q,c,m$, with
\begin{equation}\label{overeq}
 0=\sum_{k=0}^{\ell} A_k Q(h)^k M_{\delta-2m-2k}(h),\qquad
 |A_\ell|=2^{\ell-\delta}
       \frac{(\delta-2m)!}{\ell!\,(c-4-2m)!}.
\end{equation}
\item\label{equal} Take integers $d,m$ with $d\equiv c\bmod 4$ and $0\le 2m\le d$. Let $\Lambda\in 2H^2(X;\Z)$, $v=\Lambda^2\in8\Z$,
\[
 n=q+(c-d+v)/4\geq 1 .
\]
For $a=d-2m$ there are functions $B_{ijk}\colon\Z\to\Q$ depending only on $q,c,d,m,v$ such that
\begin{equation}\label{equaleq}
 \begin{split}
 D_X^w(x^m h^a)
  =\sum_{\s}\epsilon(w,K_{\s})\SW_X(\s)
   \sum_{i+j+2k=a}B_{ijk}(\Lambda K_{\s}/4)
         (K_{\s}h)^i(\Lambda h)^jQ(h)^k .
 \end{split}
\end{equation}
The indices $i,j,k$ are nonnegative. The outer sum is over structures with nonzero invariant.
\end{enumerate}
\end{proposition}

We prove \Cref{poly} in \Cref{sec:evaluate}. Its coefficients can be tested on the manifolds $Y_q$ of~\cite[Definition~4.4 and Lemma~4.5]{FLexamples}, constructed from elliptic surfaces and the rational blowdowns of~\cite[Proposition~3.5]{FPS}. For each $q\geq2$ they have $\chi_h=q$, $c=3$ and basic classes $\pm K_0$ with $K_0\ne0$. The formula for these examples follows from the elliptic surface and rational blowdown calculations of~\cite[\S8]{FS}. There is a hyperbolic pair $f_1,f_2$ perpendicular to $K_0$ such that $f_1,f_2,K_0$ are independent and $Q$ is nonzero on their common kernel.

For $r=c-3$ let $Y_q(r)$ be the blowup at $r$ points, with exceptional classes $E_s$ in cohomology. By~\cite[\S4.3, (4.3)--(4.10)]{FLW} it satisfies \eqref{witten} and the point relation. Its basic classes up to sign are
\[
 K_\varepsilon=K_0+\sum_{s=1}^r\varepsilon_s E_s,\qquad
 \varepsilon\in\{\pm1\}^r .
\]
For characteristic $w$ their signed coefficients are a common nonzero number times $\prod_s\varepsilon_s$ by~\cite[(5.11)]{FLsc}. Write $z_0=K_0h$ and $z_s=E_sh$ for $1\leq s\leq r$.

\begin{lemma}\label[lemma]{moments}
Identity \eqref{overeq} implies $M_j=0$ for $0\leq j\leq c-4$ on every $X$ in \Cref{poly}.
\end{lemma}
\begin{proof}
On $Y_q(r)$, identity~\eqref{overeq} has the form of~\cite[(5.7)]{FLsc} with $n=3$ and $i=\delta-2m-2k$. The coefficient comparison of~\cite[proof of Proposition~5.1, (5.8)--(5.13)]{FLsc} applies. For $i\geq r$ the coefficient of $z_0^{i-r}z_1\cdots z_rQ^k$ is a nonzero multiple of $A_k$, so universality forces $A_k=0$ in this range for every $X$.

The term $k=\ell$ has $i=c-4-2m$ and $A_\ell\ne0$. Starting at $m=0$ and increasing $m$ by one, every other term either has $i\geq r$ or contains a moment already known to vanish. Since $Q$ is a nonzero polynomial, this gives the asserted vanishing in the parity of $c$. Equation~\eqref{par} gives the other parity.
\end{proof}

For the point relation and \eqref{witten}, the coefficients in \eqref{equaleq} should be
\begin{equation}\label{target}
 B^*_{ijk}=\begin{cases}
 2^{m+2-c-k}a!/(i!\,k!)&j=0,\\
 0&j>0.
 \end{cases}
\end{equation}
Indeed the grading for $D_X^w(x^mh^a)$ is $a+2m\equiv-w^2-3q\pmod4$, or $a+2m\equiv c\pmod4$ for characteristic $w$. Formula~\eqref{target} is the expansion of the series in this grading~\cite[Lemma~2.4]{FLW}, with the sum written over all structures. In particular it holds on $Y_q(r)$. We will extract one linear factor from each of at least two exceptional spheres, so we need the comparison only for $i\geq2$.

\Needspace{4\baselineskip}
\begin{lemma}\label[lemma]{differences}
Under the hypotheses of \Cref{poly}, replacing $B_{ijk}$ by $B^*_{ijk}$ for all $i\geq2$ leaves the right hand side of \eqref{equaleq} unchanged.
\end{lemma}
\begin{proof}
Fix $q,c,d,m,v$. Averaging the difference at $\s$ and $\overline{\s}$ replaces $B_{ijk}-B^*_{ijk}$ by its part $F$ of parity $c+i$, so
\begin{equation}\label{fsym}
 F(-t)=(-1)^{c+i}F(t).
\end{equation}
For arbitrary integers $\gamma_1,\ldots,\gamma_r$ of even sum take on $Y_q(r)$
\[
 \Lambda=2 f_1+2b f_2+2\sum_s \gamma_s E_s,\qquad
 b=\frac{v+4\sum_s \gamma_s^2}{8}.
\]
The parity condition gives $b\in\Z$. We have $\Lambda^2=v$ and $\Lambda K_\varepsilon/4=-\sum_s\gamma_s\varepsilon_s/2$. Since $\Lambda$ has a nonzero $f_1$ coefficient, $z_0,\ldots,z_r,\Lambda h$ are independent linear forms. Their common kernel contains the subspace perpendicular to $K_0,f_1,f_2$ and the exceptional classes, where the restriction of $Q$ is nonzero. Thus adjoining $Q(h)$ preserves algebraic independence by~\cite[Lemma~4.1]{FLW}. Comparing coefficients of $(\Lambda h)^j Q(h)^k$ gives
\begin{equation}\label{differenceeq}
 \sum_\varepsilon\left(\prod_s\varepsilon_s\right)
 F\left(-\frac12\sum_s \gamma_s\varepsilon_s\right)
 \left(z_0+\sum_s\varepsilon_s z_s\right)^i=0 .
\end{equation}

If $i\geq r$, in \eqref{differenceeq} take $\gamma_1=2t$, $\gamma_s=0$ for $s>1$. The coefficients of $z_1\cdots z_r z_0^{i-r}$ and $z_2\cdots z_r z_0^{i-r+1}$ yield $F(-t)+F(t)=0$ and $F(-t)-F(t)=0$. Thus $F=0$.

Suppose $2\leq i<r$. The coefficient of $z_0z_1\cdots z_{i-1}$ leaves a product of the signs with indices $i,\ldots,r$. Put $L_0=r-i+1=c-2-i$, take $\gamma_s=1$ on these $L_0$ indices, $\gamma_1=2t-L_0$ and the other entries zero. The part with $\varepsilon_1=1$ is proportional to
\[
 \sum_{p=0}^{L_0}(-1)^p\binom{L_0}{p} F(-t+p).
\]
Reversing all signs and using \eqref{fsym} shows that the part with $\varepsilon_1=-1$ contributes the same sum, since $L_0+c+i$ is even. Hence the $L_0$-th difference vanishes on all of $\Z$. By~\cite[Corollary~4.5]{FLW} with step one, $F$ is polynomial of degree at most $L_0-1$. Parity lowers the bound to $L_0-2=c-4-i$. Each monomial on substitution into \eqref{equaleq} therefore pairs a polarization of some $M_j$, $j\leq c-4$, with copies of $h$ and $\PD(\Lambda)$. These terms vanish by \Cref{moments}.
\end{proof}

\begin{proof}[Proof of \Cref{main} from \Cref{poly}]
For $X$ as in \Cref{main} choose a characteristic $w$ and a blowup $X'$ at $N\geq2$ points with $c'=c+N\geq5$. Write $w'=w+\sum_{s=1}^N E_s$. Given $d\equiv c\bmod4$ and $a=d-2m\geq0$, apply \eqref{equaleq} with $d'=d+N$ and $\Lambda$ pulled back from a sufficiently large multiple of four times an integral class of positive square on $X$. Then $v\in8\Z$ and $n\geq1$.

Let $e_s$ be the exceptional spheres. In the coefficient of $t_1\cdots t_N$ at $h+\sum_s t_s e_s$, neither $Q$ nor $\Lambda$ contributes any $t_s$. Thus $i\geq N$ and \Cref{differences} applies. Dividing by $(a+N)!/a!$ gives $D_{X'}^{w'}(x^mh^ae_1\cdots e_N)=D_X^w(x^mh^a)$ by~\cite[(3.31)--(3.32)]{FLlinksII}.

On the abelian side the blowup formula~\cite[Theorem~26]{Br} gives the two extensions with determinants $K+\varepsilon E$, $\varepsilon=\pm1$, and unchanged invariant at each blowup. The ratio of the signs is $(-1)^{(-1-\varepsilon)/2}=-\varepsilon$, equal to $(K+\varepsilon E)e$. Summing over the two choices thus cancels the factor $1/2$ from increasing $c$ by one. We obtain
\begin{equation}\label{allcoeff}
 D_X^w(x^mh^a)=
 2^{m+2-c}\sum_{i+2k=a}\frac{a!}{2^k i!\,k!}\,M_i(h)
 \qquad (a+2m\equiv c\bmod4).
\end{equation}
The grading gives zero in the other degrees. Replacing $m$ by $m+2$ in \eqref{allcoeff} and polarizing gives the point relation. Summing for $m=0,1$ gives \eqref{witten} by \eqref{par}.

Since $b_1=0$, the point relation is strong simple type for this $w$ in the sense of Mu\~noz~\cite[Theorem~2]{Munoz}. His theorem extends it to every $w$ and gives a single set of coefficients with dependence on $w$ only through $\epsilon(w,K)$. This sign is constant on the lifts of a real exponent. Distinct exponentials are independent on any line separating their exponents, so comparison for the chosen $w$ gives \eqref{witten} for every $w$, including the case of empty support.
\end{proof}

\section{Link pairings and products}\label{sec:ends}

When two groups of instantons vary independently, the circle still acts diagonally on the product. The product formula for the link pairings below accounts for the relative circle between the groups. We use rational \v Cech cohomology on locally compact metrizable spaces of finite covering dimension.

Suppose $Z$ has an oriented open $D$-manifold $Z^\circ$ with closed complement of dimension at most $D-2$. Extension by zero identifies $H_c^D(Z^\circ)$ with $H_c^D(Z)$ by the exact sequence of the complement. We write $\int_Z$ for the resulting trace. The dimension bound can be checked on countably many locally closed manifold pieces by the countable closed sum theorem.

For a class on a closed subset with compact support there, continuity on compact pairs gives extensions to a neighborhood, relative to a closed collar of the frontier of a compact neighborhood of the support. Two such extensions agree upon shrinking and allowing a slightly larger support on the subset. We integrate products whose supports have compact intersection. In particular, if a section of an oriented rank-$e$ bundle $V$ is transverse on $Z^\circ$ and the rest of its zero set $Z'$ has dimension at most $D-e-2$, then
\begin{equation}\label{Euler}
 \int_Z e(V)\alpha=\int_{Z'}\alpha|_{Z'},\qquad
 \deg\alpha=D-e.
\end{equation}
Indeed the Thom class with support on $Z'$ uses only the restriction of $\alpha$ there, by excision and continuity. This restriction has a compactly supported representative in $Z'\cap Z^\circ$, where the ordinary Thom formula applies. Applied to the diagonal of a closed oriented base $B$, the same argument identifies integration over a transverse fiber product with the pairing of the two pushforwards on $B$. Here transversality is required on the lower strata as well.

In a family of boundary value problems the domain can change at a parameter face. We will need the boundary formula when the equations are only continuous across that face.

\begin{lemma}\label[lemma]{Stokes}
Suppose $Z$ is the union of oriented open $D$-manifolds, smooth faces of dimension $D-1$, and a closed subset of dimension at most $D-2$. On each side incident to a face assume that, off the closed subset, $Z$ is locally the zero set of a continuous map
\[
 F:[0,\eta)\times V\longrightarrow\R^e,
 \qquad \dim V=D-1+e,
\]
smooth and transverse to zero in the interior and on the face separately. Face identifications preserve the local degree. If the boundary signs cancel on internal faces, integration extends over those faces and the total external boundary integral of any $\alpha\in H_c^{D-1}(Z)$ is zero. The assertion holds with weights when the signed multiplicities cancel, using a common lift off the closed subset for faces that meet.
\end{lemma}
\begin{proof}
In local coordinates $(t,y,z)$ with $F(0,y,z)=z$, a compactly supported orientation class in $y$ extends by projection. On a sufficiently short strip $F$ is uniformly close to $z$ on the boundary of the $z$-ball over this support. Its degree there is one. The connecting homomorphism multiplies the extended class by the interval class in $t$. Pairing with the relative Thom class on the interior therefore gives precisely the boundary sign.

Every degree-$(D-1)$ class with compact support on the union of the faces and the closed subset lifts off that subset by the dimension bound. The calculation gives zero on connecting classes at internal faces, so the trace descends. On the external boundary the restriction of $\alpha$ has zero connecting class by exactness. This proves the sum formula independently of the common lift.
\end{proof}

Let $\T=U(1)$ with counterclockwise orientation act on $Z$, freely off its fixed set $F$ in a neighborhood of $F$. Suppose the free quotient $Y=(Z-F)/\T$ in this neighborhood admits the preceding trace in dimension $D-1$. Our convention is
\[
 o_Z=-\xi_{\T}\wedge o_Y,
\]
where $\xi_{\T}$ is the positive infinitesimal generator. Thus the outward radial vector followed by $\xi_{\T}$ and the orientation of the quotient of a level gives $o_Z$. The orbit map on the free part is principal even on the lower strata. Extending the circle coordinate from one orbit and averaging gives an equivariant function nonzero near that orbit, whose phase trivializes the bundle. Let $\nu$ be the first Chern class of the line defined by $(z,v)\sim(tz,tv)$.

\begin{definition}\label[definition]{linkdef}
For a class $\alpha$ of degree $D-2$ on $Y$ near $F$, with support along $F$ contained in a compact set, the \emph{link pairing} is
\begin{equation}\label{radial}
 \mathcal L_F(\alpha)=\int_Y r^*\iota\ \alpha ,
 \qquad \iota\in H_c^1((0,\eta);\Q),\qquad \int\iota=1 .
\end{equation}
Here $r$ is a continuous invariant function vanishing precisely on $F$ in a compact neighborhood of the support, $\eta>0$ is sufficiently small, and $r^*\iota$ is extended by zero.
\end{definition}

Shrinking $\eta$ and interpolating two radii preserves \eqref{radial}, since on a common outer boundary both are bounded below over the support. A regular level on all strata gives the same pairing by \eqref{Euler}. By \Cref{Stokes} it is invariant in compact families over an interval. For compact $Z$ with disjoint compact fixed components and $\alpha$ on the whole free quotient,
\begin{equation}\label{sumlinks}
 \sum_F\mathcal L_F(\alpha)=0 .
\end{equation}
Indeed the sum of the radial classes is, up to a common sign, the connecting image of $1$ on the fixed locus in $Z/\T$.

Classes on $F$ extend near $F$ by continuity, also relative to the complement of a neighborhood of a compact graph. For equivariant classes use the diagonal quotient of $Z\times S^{2N+1}$, with $2N$ larger than the degrees in question. Over $F$ this is $F\times\mathbb{CP}^N$. Over $Y$ the sphere bundle induces an isomorphism in these degrees by the Gysin sequence. Thus a polynomial in $u=c_1(\mathcal O(1))$ on the fixed set is evaluated on the link by extending its coefficients and replacing $u$ by $\nu$.

We impose incidence conditions on ideal cycles by graph classes. A symmetric product of an oriented four-manifold is an oriented rational homology manifold, since the stabilizers preserve orientation and the rational cohomology of the quotient of a link sphere is its invariant cohomology. For a bundle of such products of fiber dimension $e$, the graph of a section has a Thom class $\Theta$ of degree $e$, normalized by the positive local generator on each fiber. Duality with the graph gives uniqueness and vanishing of cohomology with this support below degree $e$ over a manifold base. The fiber normalization follows from the diagonal in a product chart. A compact polyhedron base is a retract of an open Euclidean neighborhood, so the same assertions follow by pulling back the bundle and its section along the retraction and restricting back. This proves naturality, also on unions of faces. For cycles in disjoint open sets the Thom class is the product of the corresponding classes, by the fiber normalization.

\Needspace{9\baselineskip}
\begin{definition}\label[definition]{seriesdef}
Let $Z\to B$ be an invariant family over a closed oriented manifold $B$, with $\dim Z=\dim B+6\ell$ and $\ell>0$. Suppose that near the graph of the prescribed positions the fixed set is a bundle of position spaces of fiber dimension $4\ell$. The classes $I^{[j]}\in H^{2(j+1-\ell)}(B;\Q)$ and their series are defined by
\begin{equation}\label{Idef}
 \int_B \alpha I^{[j]}
   =\mathcal L_F(\alpha\,\Theta\,\nu^j),
 \qquad
 I(u)=\sum_{j\geq0} I^{[j]} u^{-j-1},
\end{equation}
for all classes $\alpha$ of complementary degree, pulled back from $B$. We give $u$ degree two and expand at infinity. For $\ell=0$ and the fixed family $B$ alone put $I=1$.
\end{definition}

\begin{lemma}\label[lemma]{product}
For two families as in \Cref{seriesdef}, the series for their fiber product with diagonal $\T$ action and product graph constraint is $I^{(1)}I^{(2)}$. Assume that each family has a continuous radius smooth on strata off the fixed set, that the families and their levels are transverse over $B$ on all strata, and that the fixed sets and all other lower strata have codimension at least two.
\end{lemma}
\begin{proof}
Near the graphs the supports are compact. Applying Sard's theorem successively on all strata and their fiber products gives small regular sublevels $W_i$ with outer levels $L_i$. The maximum of the two normalized radii in \Cref{linkdef} computes the pairing on the boundary of $W_1\times_B W_2$ divided by the diagonal circle. The corner has opposite boundary orientations on the two faces.

Set
\[
 Q_0=(L_1/\T)\times_B(L_2/\T),\qquad C_0=(L_1\times_B L_2)/\T .
\]
The fiber of $C_0\to Q_0$ is the circle of relative phases $\psi_2-\psi_1$, where $\psi_i$ is the angle in a local trivialization of $L_i$. We insert $C_0\times[0,1]$ at the corner. Collapsing the interval factor leaves cohomology unchanged by Vietoris--Begle and preserves the trace by using a representative off the corner. A second map from the enlarged space forgets the relative phase on the two faces, mapping them to
\[
 (L_1/\T)\times_B(W_2/\T)
 \quad\text{and}\quad
 (W_1/\T)\times_B(L_2/\T).
\]
It collapses the relative circle at each end of the cylinder to $Q_0$. If $\lambda_i$ is the line with unit circle $L_i$, the quotient of the cylinder is
$\mathbb P(\lambda_1\oplus\lambda_2)$ over $Q_0$, attached to the two displayed spaces along its two sections. In the angle coordinate $0\leq\theta\leq\pi/2$ on the interval, a point with representatives $l_i\in L_i$ maps to $[\cos\theta\,l_1,\sin\theta\,l_2]$, as in \Cref{fig:corner}.

\begin{figure}[htbp]
\centering
\includegraphics{corner.pdf}
\caption{Over a point of $Q_0$ the left map collapses each vertical segment to a phase. The right map sends the two end circles to the poles and the marked segment to a meridian.}
\label{fig:corner}
\end{figure}

The graph classes extend separately on $W_i/\T$. The line associated to the circle action descends as $\lambda_i^*$ on the faces and as the dual tautological line on the projective bundle, identified at the two sections by the unit vectors. Both displayed face images have dimension below the trace dimension, also over fixed points. The top class therefore lifts relative to their union, leaving only the projective bundle. Its fiber has the complex orientation. Indeed polar coordinates take $(r_1,\psi_1,r_2,\psi_2)$ to the positive order $(R,\psi_1,\theta,\psi_2-\psi_1)$, and the remaining relative dimensions are even.

For the hyperplane class $H$ on this projective bundle, the projective bundle formula gives
\[
 \pr_* H^j=\sum_{a_1+a_2=j-1}\nu_1^{a_1}\nu_2^{a_2},
 \qquad \nu_i=c_1(\lambda_i^*).
\]
The fiber product identity following \eqref{Euler} proves the result, including the shift of the exponent of $u$ in \eqref{Idef}.
\end{proof}

\section{The monopole cobordism and its characteristic classes}\label{sec:global}

We apply \eqref{sumlinks} to the $\SO(3)$ monopole equations. A link pairing depends on the restriction of its integrand to the fixed set. At a lower level this restriction contains the incidence class of the ideal cycle in addition to the class of the smooth monopole.

Let $X,w$ be as in \Cref{poly}, and take $d\geq0$ with $d\equiv c\bmod4$ and $\Lambda\in2H^2(X;\Z)$ with $\Lambda^2\in8\Z$. The relevant Pontryagin number $p$ and complex Dirac index $n$ are
\begin{equation}\label{indices}
 p=-d-3q,\qquad v=\Lambda^2,\qquad
 n=(p+v-\sigma)/4=q+(c-d+v)/4 .
\end{equation}
We assume $n\geq1$. Since $p\equiv w^2\bmod4$, there is a Hermitian two-plane bundle $E$ with $c_1(E)=w$ and $p_1(\frsu(E))=p$. Let $W_0$ be a spinor bundle with determinant class $\Lambda-w$. A connection $A$ on $E$ with fixed determinant induces a spin connection on $W_0\otimes E$ with fixed central part. In the notation of~\cite[(2.1.10)]{FLbook} the equations for $A$ and a positive spinor $\Phi$ are
\begin{equation}\label{equations}
 \cS(A,\Phi)=
 \big(F_A^{+,0}-\tau\operatorname{cl}^{-1}(\Phi\Phi^*)_{00},
           \ D_A\Phi+\operatorname{cl}(\vartheta)\Phi\big)=0.
\end{equation}
Here $\operatorname{cl}$ is Clifford multiplication, $00$ projects to the tensor product of the two trace-free endomorphism bundles, $\tau$ is an automorphism of the self-dual forms close to the identity, and $\vartheta$ is a small complex one-form. Modulo determinant-one gauge, scalar multiplication of $\Phi$ by $z$ induces the effective action of $t=z^2\in\T$.

We choose smooth generic parameters for the instanton and monopole equations simultaneously at every level. By~\cite[Theorems~1.1 and 1.3]{Feehan}, \cite[Theorem~2.1.1]{FLbook}, the irreducible nonzero-spinor locus has dimension $2d+2n$ before division by $\T$. A split connection with nonzero spinor lies in the fixed locus. Indeed the off-diagonal equation gives $(\Phi_1\Phi_2^*)_0=0$, so the rank-one bound and unique continuation force one component to vanish identically.

At level $j$ the bundle $E_j$ has $c_2(E_j)=c_2(E)-j$, and the ideal cycle belongs to $\SymX j$. We use the space $\oM$ of all ideal solutions, with Uhlenbeck convergence off the ideal points and weak convergence of the curvature energy including the atoms. Each charge-one atom has mass one. The curvature bound limits $j$, and the compactness theorem~\cite[Theorem~2.1.3]{FLbook} applied at each level makes this finite union compact and metrizable. On the free part the dimension of level $j$ is at most
\[
 2d+2n-6j+4j=2d+2n-2j .
\]
Repeated points decrease the position dimension further.

Since $w$ pairs oddly with an exceptional sphere, the Morgan--Mrowka criterion excludes flat adjoint connections. By~\cite[Proposition~3.1, Lemma~3.2 and Corollary~3.3]{FLlinksI} the action is free away from the following fixed sets. The zero-spinor locus $F_{\rm asd}$ consists of instantons of dimension $2d$ at the top level and dimension at most $2d-4j$ including positions at level $j$. The abelian loci are
\begin{equation}\label{fixed}
 F_{\s}=M_{\s}\times\SymX\ell,\qquad
 \ell=\frac{(K_{\s}-\Lambda)^2-p}{4}\geq0 ,
\end{equation}
where $M_{\s}$ is the abelian moduli space for the induced perturbation. The embedding of~\cite[Lemmas~3.11 and 3.13]{FLlinksI} uses the ordered splitting
\[
 W_0\otimes E_\ell=W_{\s}\oplus W_{\s}\otimes L,\qquad
 c_1(L)=\Lambda-K_{\s}.
\]
The nonzero spinor determines the first summand by parallel transport. Writing $W_{\s}=W_0\otimes N$ gives $E_\ell=N\oplus(\det E\otimes N^{-1})$, and its second Chern number gives \eqref{fixed}. Isomorphisms between two such ordered splittings can be made determinant one on adjusting the second line. Hence the index in \eqref{fixed} is the structure $\s$, even in the presence of two-torsion.

By~\cite[Propositions~2.15 and 2.16]{FLlinksI}, each $M_{\s}$ is compact and smooth of dimension $2b_{\s}=(K_{\s}^2-s_X)/4$. The abelian curvature bound controls the self-dual part of $K_{\s}$, and $b_{\s}\geq0$ then bounds its anti-self-dual part. Thus only finitely many $\s$ occur, and the fixed sets are disjoint compact spaces.

Off the incidence set of the ideal points in $\oM\times X$ the adjoint three-plane bundle is defined by taking trace-free skew-Hermitian endomorphisms modulo gauge. To see continuity across levels, delete small balls about the limiting points and use the Neumann slice on the complement. Its stabilizer agrees with the global stabilizer once the balls are small enough. For nonzero spinor the complement need only contain a point of nonvanishing. For an irreducible instanton a sequence of unit parallel sections on exhausting complements would give one on the punctured manifold and hence on $X$. The remaining central stabilizer acts trivially on the adjoint bundle.

\begin{lemma}\label[lemma]{extension}
The class $-p_1/4$ of this bundle extends to an equivariant class $\gamma$ on $\oM\times X$. It agrees with the bundle class on compact subsets off incidence. Over a fixed smooth background family with ordered ideal points $y_1,\ldots,y_j$, the class is the smooth family class plus the sum of the classes of the graphs $x'=y_i$ in the extra copy of $X$.
\end{lemma}
\begin{proof}
Let $Y$ be a finite Borel approximation of $\oM$ and $S\subset Y\times X$ the closed incidence set. The space $Y$ is compact metrizable and finite dimensional by the dimension bounds on the strata. Represent the characteristic class off $S$ by a map to $K(\Q,4)$.

Near a parameter $y$, take disjoint closed four-balls containing the ideal points in their interiors, with boundary frames from the exterior slice. For each ball $D$ prescribe the relative degree
\begin{equation}\label{relchar}
 -\tfrac14 p_1(\frsu(E_{\rm smooth})|_D,\text{boundary frame})+
           \#\{\text{ideal points in }D\},
\end{equation}
with multiplicities. The frames give boundary null homotopies by contractibility of the space of orthonormal three-frames in infinite dimension. Capping in the framing gives an integral degree on the four-sphere. This integer is locally constant by Chern--Weil theory. The boundary Chern--Simons term varies continuously, and the curvature integral with the ideal masses is continuous by energy convergence and the uniform self-dual curvature bound in \eqref{equations}. For a refinement the smaller degrees add to the larger one after inclusion of the ordinary class on the intervening region, since the boundary terms cancel.

We choose a finite closed cover of $Y$ on whose intersections the systems are ordered by refinement, meaning containment of each finer ball in a coarser one. Start with closed neighborhoods whose interiors cover and whose boundaries have dimension less than $\dim Y$, using the equality of covering and small inductive dimension. On the union of their boundaries choose, at each point, balls refining every incident system. All the incident interiors of balls contain the corresponding ideal points. The new neighborhoods can avoid the nonincident closed sets. Induction on dimension gives such a cover of the union of boundaries, starting with a disjoint refinement in dimension zero. Thicken that cover slightly, preserving the containments and all empty intersections. Outside the interiors of the thickenings the remaining compact set splits into disjoint closed pieces according to membership in the original neighborhoods. Use one original system on each piece. This construction also permits prescribed finite refinement conditions on closed sets.

Replace this cover by its resolution, taking over an intersection the simplex of its indices, with the usual face identifications. The projection has simplex fibers, hence gives a cohomology isomorphism, also after crossing with $X$. At a vertex extend the characteristic map over the balls with numbers \eqref{relchar}, using the framing homotopies and a map of a four-sphere of the prescribed class. Inductively, on each simplex keep the original map outside the largest balls. On the boundary of the simplex it has already been extended there in this fashion. For a simplex of dimension $a\geq1$ and intersection $C$, the obstruction to filling one ball lies in
\[
 \check H^5\big(C\times(D^4\times\Delta^a),
                C\times\partial(D^4\times\Delta^a);\Q\big)
     =\check H^{1-a}(C;\Q).
\]
For $a=1$ it vanishes by the agreement of the two relative numbers, and for $a>1$ the group is zero. This is the extension criterion for a map to an Eilenberg--Mac Lane space, or the exact sequence of the compact pair followed by homotopy extension on the product boundary. The same argument for homotopies gives independence of the fillings with prescribed degrees. Two covers can be compared with a third refining both over every intersection, by using each of their unions with the third. Projection from the resolution of a subcover still induces the same isomorphism to the base. This proves independence, and also compatibility under restriction of Borel approximations. The balls may be chosen to avoid any given compact subset off $S$, proving the asserted agreement.

Over an ordered fixed family the difference from the background class vanishes off the union of the graphs. Indeed the complement retracts onto a compact subset, using a triangulation compatible with the diagonals. In degree four the classes with support there are generated by the separate graph classes, since intersections of distinct graphs have codimension at least eight. The coefficients can be taken equal by permutation symmetry. Evaluation on the $X$ fiber is $j$ by \eqref{relchar}, so the common coefficient is one.
\end{proof}

For a homology class $\beta$ write $\mu(\beta)=\gamma/\beta$, extending multiplicatively to insertions. On $F_{\rm asd}$ the circle acts trivially on the adjoint bundle. The restriction here is an ordinary class, with no $u$-terms, by the construction in \Cref{extension} applied before crossing this fixed set with $\mathbb{CP}^N$.

\begin{lemma}\label[lemma]{asdtrace}
For $z$ a product of points and surfaces of cohomological degree $2\delta$ with $d\leq\delta\leq d+n-1$, the link pairing at $F_{\rm asd}$ is
\[
 \mathcal L_{F_{\rm asd}}\big(\mu(z)\nu^{d+n-1-\delta}\big)
 =\begin{cases}
 2^{n-1} D_X^w(z),&\delta=d,\\
 0,&\delta>d .
 \end{cases}
\]
The orientation of the monopole space is the instanton orientation for $w$ followed by the complex Dirac orientation.
\end{lemma}
\begin{proof}
For $\delta>d$ the ordinary class on the fixed set vanishes by dimension. For $\delta=d$ we first verify
\begin{equation}\label{asdint}
 \int_{F_{\rm asd}}\mu(z)=D_X^w(z).
\end{equation}
The geometric representatives of~\cite[\S2(ii)]{KM} and~\cite[\S\S3.2--3.4]{FLlinksII} are intersection-suitable by~\cite[Lemma~3.17]{FLlinksII}. For a constraint of codimension $d_i$ supported in a suitable closed neighborhood $U_i\subset X$, let $R_i$ consist of the instantons meeting the constraint on $U_i$ together with all ideal instantons having a point there. These sets are closed by convergence on the complement of the ideal points. The neighborhoods can be chosen with total codimension at any point of $X$ at most four. At level $j>0$ at least $2d-4j$ constraints counted with codimension remain on an instanton space of dimension $2d-8j$. Thus $\bigcap_i R_i$ consists of the regular top-level intersections counted by~\cite[(3.31)--(3.32)]{FLlinksII}.

We compare this count with the extension in \Cref{extension}. Take neighborhoods of the $R_i$ intersecting only in small disjoint coordinate balls around the intersections, and denote their closed complements by $W_i$. On a compact neighborhood $V_i$ of $W_i$ and the coordinate balls avoiding incidence with $U_i$, the class is the ordinary bundle class. Its geometric representative gives a lift in $H^{d_i}(V_i,W_i)$. A lift on $(F_{\rm asd},W_i)$ exists by vanishing on $W_i$, and we can arrange that it restricts to the given one. Indeed their difference on $V_i$ comes from $H^{d_i-1}(W_i)$ and can be subtracted before restriction. The product has precisely the geometric multiplicities, proving \eqref{asdint}, with the empty product for $d=0$.

The top class now has support in these charts. The local calculation of~\cite[Lemmas~3.25, 3.27--3.28 and Proposition~3.29]{FLlinksII} applies with $d_a=2d$, $n_a=n>0$ and $\delta_c=n-1$. In our radial convention the link of a positive intersection has the complex orientation, the obstruction class is $H^{b_D}$ for $b_D=\dim_\C\operatorname{coker}D_A$, and $\nu=2H$ for the hyperplane class $H$, since $t=z^2$. Thus the local factor is $2^{n-1}$ as in~\cite[(3.60)]{FLlinksII}.
\end{proof}

Fix an abelian component and write $M=M_{\s}$, $K=K_{\s}$. Since $b_1=0$, Coulomb representatives are unique up to constant phase. Let $\U$ be the line over $M$ with equivalence $(p_0,v_0)\sim(zp_0,zv_0)$ and $U=c_1(\U)$. Thus $U$ is the negative of the point class in~\cite[(2.3.6)]{FLbook}. The induced equation is~\cite[(2.3.4)]{FLbook} with central perturbation of class $\Lambda$. Since $K-\Lambda$ pairs oddly with the exceptional sphere, there are no zero-spinor solutions. Equations~(4.5)--(4.6) of~\cite{FLlinksII} and the cobordism of~\cite[Lemma~2.17]{FLlinksI} give
\begin{equation}\label{abelianpair}
 \int_M U^{b_{\s}}=(-1)^{b_{\s}}\SW_X(\s).
\end{equation}

A scalar $z$ on the full spinor can be followed at the splitting by the gauge transformation $\diag(z^{-1},z)$. Thus the normal fields have effective weight one. The phase of the abelian representatives acts by $\diag(z,z^{-1})$ and has weight $-2$ on the off-diagonal connection and $-1$ on the second spinor. Consequently the moving part of the adjoint bundle is the real plane of a line with equivariant Chern class
\[
 \Lambda-K-2U+u .
\]
Let $S_\ell(\beta)$ denote the sum of the pullbacks of $\PD(\beta)$ to the $\ell$ point factors. By \Cref{extension}, the restrictions pulled back to $M\times X^\ell$ are
\begin{equation}\label{restr}
 \begin{split}
 \mu(h)&=\tfrac12(Kh-\Lambda h)(u-2U)+S_\ell(h),\\
 \mu(x)&=-\tfrac14(u-2U)^2+S_\ell(x).
 \end{split}
\end{equation}
Write $P_z(u)$ for the product in \eqref{restr} corresponding to $z$.

By~\cite[Lemma~3.25 and (3.72)]{FLlinksI} the moving index splits into the indices of $d^*\oplus d^+$ on $L$ and the Dirac operator on $W_{\s}\otimes L$. Since $b_1=0$, the family of Coulomb connections contracts to a fixed connection, leaving just the two phase representations. Suppressing the effective circle weight one gives
\begin{equation}\label{normalindex}
 N_{\s}=a_L\U^{-2}+a_D\U^{-1}\quad\text{in }K^0(M),\qquad
 a_L=-(\Lambda-K)^2-2q,\quad
 a_D=\frac{(2\Lambda-K)^2-\sigma}{8}.
\end{equation}
In particular, comparing the moving and total dimensions at level $\ell$ gives
\begin{equation}\label{rindex}
 \rank_{\C} N_{\s}=d+n-3\ell-b_{\s}.
\end{equation}

With the orientation of~\cite[Lemmas~2.4 and 2.6]{FLlinksII}, the lift $\Lambda-K$ gives the abelian orientation followed by the complex normal orientation. The change to $w$ contributes
\begin{equation}\label{osign}
 (-1)^{(w-\Lambda+K)^2/4}=\epsilon(w,K).
\end{equation}
Here $(K^2-w^2)/4$, $v/4$ and $(w+K)\Lambda/2$ are even. For changes of the second Chern number we use the corresponding determinant orientation by excision.

\section{Stabilization at an abelian monopole}\label{sec:stabilize}

An abelian solution shared by several balls contributes its normal index only once. We separate this index from the position variables by making the linearization at the solution invertible. The sources and constraints must all be defined away from the prescribed positions, so that they survive changes of bundle in the balls.

Let $p_0=(A_0,\Phi_0)\in M$ denote a reference split solution in local representatives. We use $W^{1,p_*}$ fields, $W^{2,p_*}$ gauge transformations and $L^{p_*}$ equations for an even integer $p_*>4$. The infinitesimal gauge action $T$ and the linearization $\LD$ of \eqref{equations} satisfy
\[
 T\xi=(-d_{A_0}\xi,\xi\Phi_0),\qquad \LD T=0 .
\]
With $T^*$ the real $L^2$ adjoint, $(T^*,\LD)$ splits into a surjective fixed operator with kernel $T_{p_0}M$ and a complex operator of weight one and index $N_{\s}$. The pair has trivial stabilizer, so $T^*T$ is invertible. Our parameters are
\[
 B=M\times X^\ell,\qquad (p_0,\mathbf x)=(p_0,x_1,\ldots,x_\ell).
\]
The marked points $x_i$ vary independently, even when they coincide. The ideal cycle varies near $\sum_i x_i$. We work near the graph of $(p_0,\mathbf x)\mapsto(p_0,\sum_i x_i)$, also after smooth pullback in the parameters.

\begin{lemma}\label[lemma]{control}
There are complex bundles $P,H$ of weight one over $B$, a source map $S$ from $P$ to the monopole equations, and linear constraints $\eta,J$ with values in $T_{p_0}M,H$ respectively, for which
\begin{equation}\label{invert}
 \op(f,\zeta)=
  \big(T^*f,\ \LD f+S\zeta,\ \eta f,\ J(f,\zeta)\big)
\end{equation}
is an equivariant isomorphism on fields $f$ and $\zeta\in P$. The constraints vanish on $(T\xi,0)$, $\eta$ induces the identity on the fixed kernel, and $H-P$ is the pullback of $N_{\s}$. Locally the added maps use only finitely many fixed compact domains away from the marks, with sources supported in their interiors.
\end{lemma}
\begin{proof}
Testing a cokernel vector on $T\xi$ kills its scalar component. Its remaining component is smooth, so sources supported off the marks span the moving cokernel. Openness of surjectivity and compactness give a bundle $P$ and sources making the moving operator onto. Its kernel $H$ has the asserted index difference.

Delete disjoint balls about the distinct marks, keeping a point of nonvanishing spinor in the complement $\Omega$. Projection modulo $\operatorname{im}T$ on $\Omega$ is the Neumann problem for $T^*T$ with prescribed normal component of the connection variation. The projection is bounded on $W^{1,p_*}$ and depends smoothly on $p_0$.

On the enlarged kernel the projected restriction together with $\zeta$ is injective for sufficiently small deleted balls. Otherwise nested kernels in finite dimension give a nonzero vector with $\zeta=0$ which is pure gauge off the marks. The potentials agree by uniqueness. Since the connection component of $T\xi=f$ prescribes a smooth covariant derivative, integration from a fixed sphere bounds $\xi$, then its first derivatives, and gives a unique limit at the puncture. The equation gives smooth extension. Orthogonality on $X$ now forces $f=0$.

Local left inverses obtained from the Gram matrices of the restricted kernels split by weight into $\eta$ and $J$. A partition of unity preserves their restriction to the kernels. The finite cover gives uniform positive separation from the marks.
\end{proof}

For nonlinear pairs near the ideal graph, each exterior restriction has a representative relative to $p_0$ in the slice
\begin{equation}\label{Neumann}
 T^*f=0,\qquad a_{\mathbf n}=0,\qquad f=(a,\phi).
\end{equation}
Here $a,\phi$ are the connection and spinor differences and $\mathbf n$ is a unit normal. The Neumann isomorphism gives existence. Uniqueness follows since gauge transformations between representatives tending to $p_0$ subconverge by their first-order equation to a stabilizer. Evaluating the constraints in the slice and transporting the sources back gives gauge-equivariant maps, smooth on fields and continuous under ideal convergence. Their linearizations are the maps of \Cref{control}, since the constraints kill gauge variations and the source vanishes at $\zeta=0$.

\Needspace{4\baselineskip}
\begin{definition}\label[definition]{stabilized}
The \emph{augmented equations} are the monopole equations with source $S\zeta$ and constraint $\eta=0$, where $\zeta$ is a variable. The \emph{stabilized equations} impose $J=0$ as well. At total charge $\ell$ above the split bundle, the \emph{remaining charge} $k$ is the second Chern number relative to that bundle in the smooth pair. The ideal cycle has length $\ell-k$.
\end{definition}

In each small ball the relative number plus the ideal multiplicity equals the number of marks there. A neighborhood in which the normalized energy is less than that number plus one gives the corresponding bounds $0\leq k\leq\ell$ ball by ball. At $k=0$ the implicit function theorem models the augmented equations on $H$. The stabilized equations have only the origin in each fiber, with the ideal cycle free to vary. We leave this level unchanged throughout.

At $k>0$ the action is free near the graph. A parallel compensating transformation with distinct eigenvalues would split the bundle over every ball. Its eigenlines on the boundary are close to the reference lines by compactness of the normalized traceless part on the exterior and nonvanishing of the spinor somewhere there. This would give relative number zero on every ball, as in \Cref{sec:balls}.

The isomorphism \eqref{invert} orients the stabilized equations at charge zero. We use determinant excision for positive charge and the product orientation on $B$, so an isolated point of $M$ retains its sign. For a complex bundle $V$ of weight one write
\[
 e_u(V)=\sum_{a=0}^{\rank V} c_a(V)u^{\rank V-a}
\]
and for a virtual bundle use the quotient expanded at infinity.

\begin{proposition}\label[proposition]{localformula}
Let $I_\ell$ be the series \eqref{Idef} for the stabilized equations over $M\times X^\ell$ with graph $\mathbf y=\sum_i x_i$, and put $I_0=1$. For $j\geq0$ with $\deg\mu(z)+2j=2d+2n-2$,
\begin{equation}\label{localformulaeq}
 \mathcal L_{F_{\s}}(\mu(z)\nu^j)
 = \frac{\epsilon(w,K)}{\ell!}
 \int_{M\times X^\ell}
 [u^{-1}]\,u^j P_z(u)\, e_u(N_{\s})^{-1} I_\ell(u).
\end{equation}
Here and below $[u^{-1}]$ extracts the coefficient of $u^{-1}$.
\end{proposition}
\begin{proof}
Put $h_0=\rank_\C H$. The augmented equations have top dimension $\dim B+6\ell+2h_0$, since each unit of charge adds six to the real index. Passing one unit of charge to the ideal cycle decreases the index by six and adds at most four position dimensions.

First, the cut $\zeta=0$ is the original monopole problem with the marks added. At a fixed pair the derivative of $\eta$ in $p_0$ along the graph is $-\id$, since $\eta$ restricts to the identity on the abelian tangent space and annihilates gauge variations. The implicit function theorem on the exterior restrictions determines $p_0$ uniquely nearby. Thus this cut is already regular on the free strata by \Cref{sec:global}. Keeping it fixed, we use \Cref{regular} to make the augmented equations and the cut $J=0$ regular there.

For the augmented equations we use \eqref{Idef} with the same graph of codimension $4\ell$. The additional $2h_0$ dimensions change the degrees of the coefficients of $C(u)=\sum_{i\geq0} C_i u^{-i-1}$ to
\[
 \deg C_i=2(i+1-\ell-h_0).
\]
For $\ell>0$, applying \eqref{Euler} to $J$ shows that
\[
 I_\ell=e_u(H)C .
\]
The cut computes the negative powers of $e_u(H)C$, which are all its terms because $C$ starts at $u^{-\ell-h_0}$ or lower. The cut $\zeta=0$ similarly gives the negative powers of $e_u(P)C$. Only those powers can contribute to $[u^{-1}]$ after multiplication by $u^jP_z(u)$. The ratio is $e_u(P)/e_u(H)=e_u(N_{\s})^{-1}$. For $\ell=0$ we may add a variable with zero source and identity constraint to make $h_0>0$. The augmented link is then $\mathbb P(H)$ and the projective bundle formula gives $C=e_u(H)^{-1}$.

Forgetting $p_0$ on the original space preserves orientation, since $-\id$ in the $\eta$ constraint has even rank. The moving factors have complex orientations, leaving the sign \eqref{osign}. At a fixed cycle $y$, the graph class on the marks is the pullback of the local orientation class at $y$ under $X^\ell\to\SymX\ell$. Its integral is $\ell!$ even on the diagonals, since this is the degree on the open stratum and every local orientation class has the same image in top cohomology. The sign of interchanging the two variables of the diagonal is positive. Extending the graph class by zero near the graph and integrating over the marks gives the same constant near the fixed set by continuity. With this support, \eqref{restr} can be evaluated at the marks and $p_0$ because its restrictions agree there, also in the finite Borel approximation. This proves \eqref{localformulaeq}.
\end{proof}

\begin{lemma}\label[lemma]{independent}
The class $I_\ell$ of the stabilized equations in \Cref{stabilized} is independent of the exterior data of \Cref{control} and of the regularizations. It is natural for pullback of the data and the marks by smooth submersions of closed oriented parameter manifolds.
\end{lemma}
\begin{proof}
The relative perturbations of \Cref{sec:regular} and \Cref{Stokes} give independence of regularization. For two choices of exterior data adjoin each source bundle to the other with zero source and identity constraint. This leaves the space and orientation unchanged. Use the two source maps with coefficients $\cos\theta,\sin\theta$ for $0\leq\theta\leq\pi/2$. At least one is active, so the moving operator stays onto before imposing $J=0$. Its kernels form a bundle. The left inverses in \Cref{control} extend with prescribed ends by affinity of the condition on the kernels. Nonlinear extensions agreeing to first order interpolate in the exterior slices with unchanged linearization at the graph.

For an oriented submersion $q':B'\to B$, pullback preserves transversality on every stratum and the graph Thom class. For $Q':Y\times_B B'\to Y$ on the free quotient, orient the fibers last. The relative dimensions before quotient are even and the circle generator comes first. For the projections $p_Y,p'_Y$ to the parameter spaces, integration along the fibers gives
\[
 Q'_!\big((Q')^*(r^*\iota\,\Theta\,\nu^j)(p'_Y)^*\alpha'\big)
 =r^*\iota\,\Theta\,\nu^j\,p_Y^*(q'_!\alpha').
\]
Indeed the Thom construction for an embedding of $B'$ over $B$ in $B\times\R^N$ pulls back to $Y$ and commutes with extension by zero. On top classes it commutes with the trace by taking representatives off lower strata and internal faces. This proves the assertion by \eqref{Idef}.
\end{proof}

Products of the classes $I_\ell$ describe contributions from groups of distinct points. M\"obius inversion separates the contribution of the small diagonal. For $\ell\geq1$ and $\varnothing\ne S\subset\{1,\ldots,\ell\}$ write $I_S$ for the pullback of $I_{|S|}$ to the factors indexed by $S$ over the same $M$. Let $\Pi_\ell$ be the lattice of partitions ordered by refinement. Its M\"obius function from $\pi$ to the one-block partition is~\cite[\S7, Proposition~3]{Rota}
\[
 m(\pi)=(-1)^{|\pi|-1}(|\pi|-1)! .
\]
Let $\Delta:M\times X\to M\times X^\ell$ be the small diagonal in the position factors. The Gysin homomorphism is denoted by $\Delta_!$.

\begin{theorem}\label{local}
For every $\ell\geq1$ there are universal polynomials $J_{\ell,j}$ in $e(TX),p_1(TX),K,\Lambda,U$ such that
\begin{equation}\label{cumulant}
 \sum_{\pi\in\Pi_\ell}m(\pi)\prod_{S\in\pi} I_S
    =\Delta_!\left(\sum_{j\geq0} J_{\ell,j}\,u^{-j-1}\right).
\end{equation}
Each $J_{\ell,j}$ has degree $2(j+3-3\ell)$ and vanishes if this is negative. The constant $J_{1,0}$ has absolute value one.
\end{theorem}

We prove \Cref{local} in \Cref{sec:diagonal}. The comparison requires boundary conditions that permit the balls to change as the marks move.

\section{Boundary conditions on disjoint balls}\label{sec:balls}

The connection on a ball may have nonzero relative second Chern number. On the complement we want to take linear combinations of fields. To do both we divide by gauge transformations equal to the identity on each ball boundary and keep the exterior fields in a fixed slice. The tangential connection and the spinor then have well-defined boundary values. The normal connection component on the inside is free.

Let $V$ be a Euclidean space. Tensoring \eqref{invert} with $V$ gives the exterior linear problem, including its auxiliary variables. To each of finitely many disjoint balls assign an orthonormal list $v_1,\ldots,v_m\in V$, constant in the spatial variable. In these directions the full monopole equations hold near the closed ball. The orthogonal complement extends across the ball as small fields in the reference bundles. It can have smooth lower order terms with zero differential at zero, independent of the listed components there.

The exterior equation $T^*f=0$ holds componentwise. In the monopole equation, if $\mathcal Q$ denotes the quadratic remainder in \eqref{equations} at the reference solution, the term corresponding to $v$ has the form
\begin{equation}\label{nonlinear}
 \beta\,v\,\mathcal Q(\pair v f),
\end{equation}
where the pairing contracts the $V$ factor and the cutoff $\beta$ equals one near the ball. The nonlinear sources and constraints of \Cref{control} can be interpolated to their linearizations outside the balls, since their supports avoid all boundary collars. Every such remainder has zero differential at the origin. The additional perturbations used for transversality will be described in \Cref{sec:regular}.

For the comparison with $S^4$ we also take direct sums on different closed manifolds whose data agree isometrically on an open ball. The summands can mix through \eqref{nonlinear} there and are separate outside. The following properties of the exterior operator suffice. Before cutting, it is invertible and agrees near the balls and collars with the linearization at a solution. All equations except the scalar one annihilate $T\xi$. The scalar operator $T^*T$ is a covariant Laplacian with nonnegative potential, possibly with a positive finite-rank term supported off the balls, and $T$ has trivial kernel on the outer region with the prescribed exterior condition. The compact modifications in \Cref{sec:diagonal} will preserve these properties.

\begin{definition}\label[definition]{interfaces}
On each innermost ball a listed direction carries a pair with fixed determinant and a \emph{framing}, an identification with the reference bundle on the boundary. Its relative second Chern number classifies the bundle up to framed isomorphism. We divide by $W^{2,p_*}$ determinant-one transformations with identity boundary value. In the framing, the differences from the reference pair satisfy
\begin{equation}\label{inner}
 a_{\tan,\mathrm{out}}=a_{\tan,\mathrm{in}},\qquad
 \phi_{\mathrm{out}}=\phi_{\mathrm{in}},\qquad
 a_{\mathbf n,\mathrm{out}}=0 .
\end{equation}
All other components extend through the ball in $W^{1,p_*}$.

For nested systems, each smaller ball lies strictly inside a ball of the next system and its list is a sublist of the enclosing one. Boundary collars are disjoint. Each listed direction satisfies the full monopole equation throughout its ball, extending across smaller balls where the direction is absent from the list. At intermediate boundaries the tangential and spinor traces agree and
\begin{equation}\label{transmit}
 a_{\mathbf n,\mathrm{out}}=(1-\Pi+\lambda\Pi)a_{\mathbf n,\mathrm{in}},
 \qquad 0\leq\lambda\leq1 ,
\end{equation}
where $\Pi$ projects onto the listed directions and $\mathbf n$ points out of the ball on both sides. Both sides satisfy $T^* f=0$. At an innermost boundary the condition is \eqref{inner}, with the interior scalar equation implemented by a Dirichlet slice.
\end{definition}

The Dirichlet gauge Laplacian is invertible. To prescribe tangential and spinor variations in the interior slice, extend them into a collar by a trace right inverse and project to the slice. This preserves both traces and gives Banach manifold charts for the matching conditions. The exterior fields, including those in intermediate annuli, are small in piecewise $W^{1,p_*}$. On an innermost ball smallness modulo framed gauge is required only at zero remaining charge.

Each listed direction in an innermost ball has a fixed total positive charge equal to the number of its marks. At every level we use the bundle of the remaining charge and record the ideal points with multiplicity. All the equations apply to the smooth fields on that level. We work near the graph, with marks and ideal points away from the collars.

The effective circle acts by spinor multiplication by $z$ followed by $\diag(z^{-1},z)$ in the reference splitting. On a charged ball any extension of the boundary action, obtained by a path to the identity on a collar, gives the same action of $t=z^2$ modulo framed gauge. If $t\ne1$ fixes a pair, a parallel automorphism has distinct boundary eigenvalues. Its eigenlines split the bundle over the ball. Their frames can be matched to the split frames since maps $S^3\to U(1)$ extend. The relative number is zero. Hence the action is free whenever any remaining charge is positive.

\Needspace{4\baselineskip}
\begin{lemma}\label[lemma]{scalar}
For the charge-zero bundles let the gauge parameter $\xi$ be continuous and piecewise $W^{2,p_*}$. Impose \eqref{transmit} on the connection part of $T\xi$, with $\lambda=0$ at innermost boundaries. Then $T^*T$ is invertible with these conditions, also for prescribed normal jumps in $W^{1-1/p_*,p_*}$. The same holds on the exterior with the listed interior directions omitted and Neumann conditions there, or inside a ball with Dirichlet data at its outer boundary.
\end{lemma}
\begin{proof}
Reflect the inner collar across an interface. The difference of the potentials satisfies a Dirichlet condition and their sum with weights $1,\lambda$ a Neumann condition, up to lower order terms. This change of variables has determinant of absolute value $1+\lambda$. In the other directions use $\lambda=1$. The complementing condition and the $W^{2,p_*}$ boundary estimate therefore hold also at $\lambda=0$. First-jet extensions lift inhomogeneous jumps and identify the domains continuously in $\lambda$.

At weight one the problem with all interiors retained is the uncut problem. Omitting the inner directions gives the self-adjoint Neumann problem for the form $\|T\xi\|^2$ on the remaining components. The variant with outer Dirichlet data is likewise self-adjoint. The Fredholm index is consequently zero throughout.

For a kernel vector start with weight matrix $1$ on the outside and multiply by $1-\Pi+\lambda\Pi$ on crossing each interface inward. The projections commute along a nested chain, and the operators in mixed copies agree wherever the matrices act. Integration by parts against the weighted potential cancels the interface terms and leaves a sum of squared weighted $T$ norms. The nonlocal positive term has weight one. Thus $T\xi=0$ in every component of positive weight, and the exterior kernel condition and parallel transport give $\xi=0$ there. Where a component first receives weight zero its outer Dirichlet value is now zero. Restarting with weight one on that component proves vanishing through the remaining interfaces.
\end{proof}

\begin{lemma}\label[lemma]{linear}
At zero remaining charge the linearization of the stabilized problem at the reference solution with any interfaces is an isomorphism in the field and auxiliary variables. At remaining charge $k$ the vertical differential is Fredholm of real index $6k$. The scalar equations on the exterior form a submersion of the matched field space.
\end{lemma}
\begin{proof}
At charge zero include $T^*$ on the inner pieces to impose the Dirichlet slice. The uncut isomorphism solves the equation for piecewise $L^{p_*}$ data. Adding $T\xi$ with $T^*T\xi=0$ on the pieces corrects the normal jumps by \Cref{scalar}. Continuity of $\xi$ preserves the tangential and spinor traces, and all other equations annihilate these gauge variations. Conversely, correcting a kernel vector to weight one gives an uncut kernel vector. Thus the original vector is pure gauge and \Cref{scalar} with its original weights gives zero. At arbitrary charge the exterior version of \Cref{scalar} solves the scalar equations, and the tangential and spinor variations extend to the inner slices by \Cref{interfaces}.

For the index comparison keep the inner scalar equations on unrestricted variations. Zeroth order terms, finite-rank terms and the perturbation differentials of \Cref{sec:regular} are compact. Represent the bundle change inside disjoint small balls, one for each unit of charge. Compare the charged problem plus charge-zero operators on four-spheres with the uncharged problem plus charge-one sphere operators. In each common annulus identify the principal symbols and rotate the fields and targets through a cutoff angle from $0$ to $\pi/2$. This exchanges the two inner bundles up to one minus sign. The commutator is of order zero and the rotation misses every interface. The two sums are thus equivalent modulo compact operators. On $S^4$ the real index changes by eight for $d^*\oplus d^+$ and by $-2$ for the coupled Dirac operator, giving $6k$.
\end{proof}

We orient the determinant at charge zero by the isomorphism and the ratio of the two sphere determinants by instanton addition~\cite[\S3(d)]{Donaldson} and the complex Dirac orientation. We identify scalar targets by the sign of $T^*$ in both deformation operators. The rotations of \Cref{linear} and transport in the affine space of compact differences then orient the charged problem.

\Needspace{4\baselineskip}
\begin{lemma}\label[lemma]{orient}
This orientation is well defined on the framed quotients, is multiplicative for direct sums, and on the uncut problems uses the instanton comparison in \eqref{osign}.
\end{lemma}
\begin{proof}
Isotopies of balls, oriented frames or cutoffs give homotopic transports. Two framed identifications differ by a gauge transformation deformable to the identity on a collar. Exchanging an interior ball containing its support with the corresponding region on a sphere intertwines the transformation with its extension by the identity there. Transporting the path of compact differences by the transformation reduces its sign to the sign on the closed sphere. This is positive by~\cite[Corollary~3.22]{Donaldson} and the complex Dirac orientation. Retaining the inner scalar equations gives the same comparison between Dirichlet slices. Permuting units preserves signs because their relative index is even, and disjoint rotations commute.

It remains to compare the rotation with instanton addition on the closed problem. After deforming away compact couplings only the real instanton operator matters. For one unit, let $D$ be the direct sum of the two initial operators on $X$ and $S^4$, made identical with flat data in two coordinate balls. Let $R_t$ rotate by $t\pi/2$ on a smaller ball and by zero off the chart, interpolating on a fixed annulus. Then
\[
 D_t=R_t^{-1}D R_t=D+C_t,
\]
where $C_t$ has order zero and is supported in the annuli. After inserting a flattened instanton of scale $\varepsilon$ in the smaller ball on $X$, the same $C_t$ defines $D_{t,\varepsilon}=D_{0,\varepsilon}+C_t$. At $t=1$ this is the operator identified by rotation with the instanton on $S^4$. Thus on the unmodified pair transport is by $R_t$ and on the modified pair it is by compact differences.

We use the stabilized kernels in~\cite[(3.17)--(3.20) and Remark~3.21]{Donaldson}. The extra point here is uniformity for the annular terms mixing the two manifolds. If $S$ stabilizes $D$, then $S_t=R_t^{-1}S$ stabilizes $D_t$. Cut it off near the insertion as in that construction. Failure of a uniform $L^2$ right inverse bound would give unit target vectors with stabilized adjoint tending to zero as $\varepsilon\to0$ and $t$ tends to a limit. The Weitzenb\"ock estimate for $(-d_A^*\oplus d_A^+)(-d_A^*\oplus d_A^+)^*$ bounds their covariant $W^{1,2}$ norms. Indeed $C_t$ is uniformly bounded and the self-dual curvature on the cutoff annulus of radius $M_0\sqrt{\varepsilon}$ is $O(\varepsilon^2/(M_0\sqrt{\varepsilon})^4)$. The $L^4$ bound on the norms prevents loss of $L^2$ mass at the insertion. Compactness off it and a shrinking cutoff give a unit element in the stabilized adjoint kernel at the limit, a contradiction.

The eight vectors of~\cite[(3.17)--(3.18)]{Donaldson} are supported where $C_t=0$. Their normalized errors are small for large $M_0$ and then small $\varepsilon$. The cutoffs of $R_t^{-1}\ker(D\oplus S)$ have uniformly vanishing errors, since the shrinking cutoffs have gradients tending to zero in $L^2$. The two spaces are asymptotically orthogonal. By the right inverse estimate and index increase of eight, projection to the new stabilized kernel is an isomorphism. It realizes instanton addition at both ends with the same orientation, since negating all eight vectors has positive sign. Elliptic regularity identifies the stabilized kernels in the two Sobolev norms. Transporting successively for each unit and restoring the complex and finite-dimensional factors proves the assertion.
\end{proof}

The endpoints of \eqref{transmit} allow us to change the system of balls. In \Cref{fig:balls} all three marks have the same direction. At $\lambda=0$ there is one framed ball of charge three and at $\lambda=1$ there are two of charges two and one. For an enclosing ball at weight zero the equations and perturbations in its listed directions are pulled back from that framed ball by the identification below. The exterior data stay fixed.

\begin{figure}[htbp]
\centering
\includegraphics{balls.pdf}
\caption{The marks stay fixed as the weight varies. The solid circles carry the framed condition \eqref{inner} and the dashed circle carries \eqref{transmit} with outward normal $\mathbf n$.}
\label{fig:balls}
\end{figure}

\begin{lemma}\label[lemma]{forget}
An interface of weight one can be removed. At weight zero one can take the enclosing ball as innermost, adding the charges and removing its smaller interfaces in each listed direction. These identifications of solution germs are equivariant orientation-preserving homeomorphisms on each level, smooth for fixed domains on that level. Successive removals commute. Varying the interior weights on a zero face gives a product with the corresponding cube.
\end{lemma}
\begin{proof}
At weight one the full trace matches, giving a single $W^{1,p_*}$ field with $L^{p_*}$ equation. At weight zero consider one listed direction. The interior pieces have matching tangential and spinor traces. A gauge transformation equal to one on an interface can have arbitrary normal derivative there. Exponentiating a $W^{2,p_*}$ first-jet extension removes the normal jump. Two resulting pairs are gauge equivalent on the enclosing ball, since the equation for a transformation between matched connections forces its first jets to match. Ideal points in the smaller interiors are unchanged. The relative numbers add in the reference identifications.

Conversely, for a pair close to the ideal graph choose a representative close to the reference in the region between the outer boundary and the smaller framed pieces, with prescribed outer frame. Formula~\eqref{relchar} fixes the inner bundle numbers. On the intermediate region solve for a continuous piecewise $W^{2,p_*}$ transformation equal to one on the outer boundary, imposing $T^*f=0$, the intermediate normal jumps and the innermost exterior Neumann condition. Its derivative is the Dirichlet isomorphism of \Cref{scalar}. The implicit function theorem gives a unique small solution uniformly over the cube of weights. Extend the inner boundary values on collars. The choices differ by framed gauge, and changes between small initial representatives are small by the gauge equation with fixed outer trace. This construction acts independently in each listed direction and preserves the orthogonal complement.

The adjustment uses only the intermediate regions, so it is continuous in the ideal topology and smooth on each slice. Uniqueness gives equivariance and compatibility with successive removals.

For the determinant, the additional variables over a merged variation are the intermediate gauge parameters with outer Dirichlet value. If $T_f$ is the infinitesimal action at the pair, their block in the scalar equations is $T^*T_f$ with the normal conditions on $T_f\xi$. This block is invertible near the reference by \Cref{scalar}. The monopole equations on their zero set have zero derivative along these gauge directions by covariance. Lifting a merged variation by the preceding collar corrections therefore gives a triangular operator with diagonal blocks the merged differential and $T^*T_f$. The corrections miss the smaller balls used for excision in \Cref{linear}. Deforming the invertible block to its reference and the off-diagonal block to zero commutes with that excision. At charge zero both orientations are those of isomorphisms, proving the sign assertion.
\end{proof}

\section{Compactness and transversality for varying balls}\label{sec:regular}

As a marked point moves, it may be convenient to replace several balls by one. The corresponding parameter spaces have faces on which an interface disappears. A perturbation prescribed on such a face has to remain continuous when a smooth instanton becomes an ideal point. We first specify the coordinates and estimates in which these two requirements are compatible.

\subsection{Compactness with sources}

Near a parameter with fixed lists of nested balls, identify the domains and collars by smooth orientation-preserving diffeomorphisms with bundle lifts. Orthogonal changes of basis can be constant on each largest ball and interpolated to the identity just outside, since smaller lists are sublists. Transport the entire adjoint connection on every framed ball, using spinor identifications preserving the boundary splitting. In these coordinates both the action of gauge transformations and the curvature four-form are unchanged when the reference pair and metric vary.

For the exterior fields subtract the new reference pair. Extend the resulting tangential and spinor trace differences into disjoint exterior collars. In a fixed conormal splitting the normal component is determined by its trace and the tangential component, so a further trace extension imposes \eqref{transmit} at each intermediate interface. These bounded affine changes identify the matched domains before imposing $T^*$, equivariantly and compatibly with framed gauge. On the closed manifold without interfaces we transport the entire connection.

By the separation in \Cref{control}, the collar isotopies may be the identity on each exterior domain $\Omega$ used in the chart. When the constraints are linear and the radial integral of \Cref{flatten} is present, we fix the normal coordinates throughout the integration annulus. The balls then move strictly inside its inner radius. The identification can be cut off beyond the annulus before reaching $\Omega$. The sphere charts likewise fix the support of the framing density. The unperturbed coefficients are then smooth on each piece and the derivatives in the field variables are norm continuous up to its faces.

Denote the perturbations of the self-dual and Dirac equations by $B_+$ and $G_-$. On the framed balls assume
\begin{equation}\label{sourcebound}
 |B_+|+|G_-|+|\nabla_A B_+|+|\nabla_A G_-|\le C
\end{equation}
almost everywhere in each listed direction. Elsewhere, including components continuing through the balls, the sources are bounded in piecewise $W^{1,p_*}$. Perturbations of the finite-dimensional constraints are bounded, and the scalar equation is unchanged. We require that strong $W^{1,p_*}$ convergence on compact subsets off the limiting ideal points in the allowed gauges, together with weak convergence of the energy measures, imply $L^{p_*}$ convergence of the sources on those subsets and convergence of the finite-dimensional terms. On the closed manifold the same conditions apply in balls about the marks and in exterior slices.

\begin{lemma}\label[lemma]{compact}
Under these assumptions the solution spaces of \Cref{sec:stabilize,sec:balls}, including all ideal levels, are locally compact near the graph. On sufficiently small closed neighborhoods convergence is strong in piecewise $W^{1,p_*}$ off the limiting ideal points in the allowed gauges. Energy can concentrate only in the prescribed interiors, in integer units.
\end{lemma}
\begin{proof}
In a chart as above take small closed balls for the exterior $W^{1,p_*}$ norms and the finite-dimensional variables. On each framed ball we restrict the trace-free energy measure, including ideal atoms, to a closed weak neighborhood of the reference measure. The total mass can be required to be strictly less than the assigned charge plus one, with a uniform margin, and the mass off smaller neighborhoods of the marks to be small. Indeed the reference curvature is bounded and we may shrink the balls, using continuous test functions equal to one on the closed collars. In the problem without interfaces the exterior slice includes an extra collar. Finitely many charts suffice.

The exterior bound controls the boundary spinor. The Weitzenb\"ock formula for \eqref{equations} with the positive scalar Laplacian gives
\[
 \tfrac12\Delta|\Phi|^2+\tfrac12|\nabla_A\Phi|^2+c_0|\Phi|^4
       \le C_0(1+|\Phi|^2),\qquad c_0>0 .
\]
For $\tau$ close to the identity the trace-free quadratic term paired with $\Phi$ bounds $|\Phi|^4$ from below up to a positive factor. The gradient square and \eqref{sourcebound} absorb the source terms, including $\nabla_A G_-$, and the lower order perturbations. The weak maximum principle bounds $\Phi$, hence $F_A^{+,0}$. The relative Chern number and the boundary Chern--Simons integral then control the total energy. The boundary integral is continuous in the common tangential trace in $W^{1-1/p_*,p_*}$ by extension to a collar.

Pass to a weakly convergent subsequence of the measures. Off finitely many concentration points use Uhlenbeck gauges~\cite[Theorem~2.1]{Uhlenbeck}, in the given metric by~\cite[Theorem~B]{Wehrheim} with $q=2$, $p=3$ in dimension four. In scaled coordinates the connection form $a$ is small in $W^{1,2}$. Apply the inhomogeneous interior estimate~\cite[Proposition~3.9]{FLregular} with exponent three to $(a,0)$ relative to the flat connection. The divergence and spinor entries are zero, and the self-dual entry $F_A^{+,0}$ is bounded. Thus on nested smaller balls
\begin{equation}\label{interior}
 \|a\|_{W^{1,3}}\leq C\big(\|F_A^{+,0}\|_{L^3}+\|a\|_{L^2}\big).
\end{equation}
The constants are uniform in the rescaled charts by the local estimate in the proof there, since the metric coefficients converge smoothly. Now $a\in L^{12}$, so the quadratic term is in $L^6$. Interior estimates give a bound in $W^{1,6}$ and then $W^{1,p_*}$. The Dirac equation and the spinor bound give the latter estimate for $\Phi$ as well. By \eqref{sourcebound} the sources in these gauges are precompact in $L^{p_*}$. The same conclusion holds for piecewise $W^{1,p_*}$ bounds across a fixed smooth interface. Rellich compactness and the equations thus give strong $W^{1,p_*}$ convergence locally.

On an innermost collar in a listed direction the first-jet extension of \Cref{forget} removes the normal jump. Tangential and spinor matching give the monopole equations weakly on the two-sided collar with bounded, possibly discontinuous, right hand sides. The exterior norm and the interior measure bound make the energy small there. Estimate~\eqref{interior} and the subsequent bootstrap use only the self-dual bound for the connection. The transition from the original outer gauge to this gauge is therefore bounded in $W^{2,p_*}$ on the outer half by the gauge equation. This preserves precompactness of the outer sources in $L^{p_*}$. On the inner half the bound is covariant, so the two-sided representatives converge strongly.

We must return to the prescribed exterior gauge. Let $g$ carry a converging representative $A'$ to $A_{\rm out}$. On a smaller outer half collar $g$ subconverges in $C^1$. Taking divergence in
\[
 dg=gA'-A_{\rm out}g
\]
gives a Laplace equation for $g$. The derivatives of $A'$ converge in $L^{p_*}$, the scalar equation expresses the divergence of $A_{\rm out}$ in lower order terms, and $A_{\rm out}$ subconverges in $C^0$. The normal derivative is determined by the converging normal trace of $A'$ and the reference component in \eqref{inner}. The Neumann estimate gives strong $W^{2,p_*}$ convergence on a smaller half collar. Extending the logarithm of the change from the limiting transition function across the collar restores the framing. On compact subsets the remaining transition functions converge in $W^{2,p_*}$ by the same first-order equation. A partition of unity followed by projection to determinant-preserving unitary isomorphisms patches the nearby identifications relative to the smaller collars.

To recover convergence on the entire exterior we cut off the listed components in these collars and extend them by zero towards the centers in the reference bundles. The other components already extend across the balls. The fields are bounded in the charge-zero domain of \Cref{linear}, and their images under the linearization are precompact. Indeed the cutoff commutators lie in the collars, the exterior quadratic terms are precompact by $W^{1,p_*}\hookrightarrow C^0$, and the finite-dimensional sources use bounded coefficients and exterior gauge changes bounded in $W^{2,p_*}$. The remaining perturbations have the stated piecewise bounds. The inverses in \Cref{linear} vary continuously in fixed coordinates, giving strong exterior convergence. Without interfaces the interior argument in Coulomb gauges applies throughout, with the exterior restrictions of \Cref{control}.

To extend a punctured limit, rescale shrinking annuli about the puncture to a fixed annulus. The curvature energy tends to zero by finite energy, and the rescaled self-dual curvature tends to zero uniformly. In a finite cover of a smaller annulus the small-energy gauges and \eqref{interior} therefore give connection forms tending to zero in $W^{1,3}$. In particular the curvature tends to zero in $L^3$ on this annulus, since $W^{1,3}$ embeds in $L^{12}$. Apply~\cite[Theorem~A]{Wehrheim} on the closed smaller annulus with exponent three. Its limiting connection is flat, hence trivial up to gauge by simple connectivity. Rellich compactness gives convergence to zero in $L^4$ in this gauge.

We can now apply the annular cutoff of~\cite[(4.3) and the proof of Theorem~4.10]{FLregular}. In the flat trivialization we replace $a$ by $\beta a$, with $\beta$ zero on the inner collar and one on the outer collar. The three curvature terms $\beta F_A^0$, $d\beta\wedge a$ and $(\beta^2-\beta)a\wedge a$ all tend to zero in $L^2$ in scaled coordinates. Extension by zero thus fills the puncture at arbitrarily small energy cost. The filled connections are $W^{1,3}$, sufficient for the small-energy theorem on a fixed small ball. Weak compactness in the resulting Coulomb gauges gives a $W^{1,2}$ representative through the point. On compact subsets off the point it represents the given connection by the gauge equation, initially with weak $W^{2,2}$ bounds. The bounded spinor equation extends distributionally by a shrinking cutoff and the curvature equation holds almost everywhere. Applying \eqref{interior} and the bootstrap again gives $W^{1,p_*}$ across the point and $W^{2,p_*}$ transition gauges off it.

On enclosing spheres the relative Chern formula and strong collar convergence identify the defect beyond the existing ideal atoms with a difference of integers as the sphere shrinks. The self-dual integral tends uniformly to zero. Hence each new atom has positive integral mass. The mass bounds prevent loss beyond the assigned charge. Continuity of the sources gives the limiting equations off the points and thus almost everywhere on the extended bundles.

For metrizability use the exterior and finite-dimensional coordinates, the measures and the restrictions modulo gauge to a countable exhaustion by compact subdomains obtained by deleting balls with centers in a dense set and rational radii. Use the prescribed frames, or connected exteriors retaining a nonzero spinor in the unframed case. Each restriction takes values in a separable metrizable Sobolev quotient on the open measure set where the subdomain has no atom of mass at least one. Map into the cone on that quotient with radial coordinate the distance to the complement of the open measure set, using the vertex elsewhere. These maps and the other coordinates induce the stated convergence and separate limits, since the measures determine the atoms and the gauge equation extends identifications between regular limits over the punctures. This embeds the neighborhoods in a countable product of metrizable spaces. Sequential compactness now gives the assertion.
\end{proof}

\subsection{Perturbations on the ideal levels}

A perturbation defined using a representative on the complement of small balls must persist when curvature concentrates inside them and disappear if an ideal point crosses their boundaries. We need a cutoff that is smooth along each stratum and continuous as the stratum changes. The energy density depends on the metric, which can change in extending a perturbation from a parameter face. Instead, on the disjoint union of the framed domains use the Chern--Weil form $\omega_A$ for $-p_1/4$, positive on anti-self-dual curvature, and the two measures
\begin{equation}\label{density}
 \mathfrak m_A=\omega_A+\sum_y m_y\delta_y,\qquad
 |\mathfrak m_A|=|\omega_A|+\sum_y m_y\delta_y .
\end{equation}
Here $m_y$ is the multiplicity of the ideal point $y$. Both measures are independent of the metric. In the topology of \Cref{compact} they converge weakly. Indeed normalized energy minus $\mathfrak m_A$ is twice the self-dual energy density. Its mass converges by the relative Chern formula and convergence of the tangential boundary traces. It converges strongly off the points and, by nonnegativity, has no concentration there. Energy minus $|\mathfrak m_A|$ lies between zero and this difference. In what follows we impose continuity of the sources for convergence off the points together with weak convergence of both measures in \eqref{density}. This condition is preserved by transport of the whole connection in our coordinates.

\begin{lemma}\label[lemma]{atomcut}
Let $C$ be a compact subset of the interior and $m\geq0$ an integer. Near any configuration with at most $m$ ideal points in $C$, counted with multiplicity, there is a scalar cutoff equal to one at that configuration and zero near every configuration with more than $m$ points in $C$. It is continuous for the convergence just described and smooth on each level in the fields and ordered positions, with derivatives bounded on bounded field charts.
\end{lemma}
\begin{proof}
At each scale $r=2^{-a}r_1$, $a\geq0$, cover $C$ by finitely many balls of radius $r/4$ centered in $C$. For each center use a smooth function with values in $[0,1]$, equal to one in radius $r$ and supported in radius $2r$. For each collection of at most $m+1$ functions at that scale let $\psi$ be one minus the product of their complements. Take the product, over all scales and collections, of the factors
\begin{equation}\label{detector}
 \chi_m\left(\int\psi\,d\mathfrak m_A\right),\qquad
 \chi_m(t)=
 \begin{cases}
 1 & t\leq m+1/4,\\
 0 & t\geq m+1/2 ,
 \end{cases}
\end{equation}
with a smooth transition in $[0,1]$.

If $C$ contains at least $m+1$ points, a sufficiently fine collection covers that multiplicity while the smooth part has arbitrarily small mass on its support. This one factor is zero on a neighborhood. Otherwise all sufficiently small scales give ones, uniformly along any convergent sequence. Indeed a subsequence of the at most $m+1$ centers would otherwise converge to a finite subset of $C$. Every closed neighborhood of this subset would have limiting $|\mathfrak m_A|$-mass at least $m+1/4$ by weak convergence, so the subset itself would have at least this mass. Taking $r_1$ small makes the product one at the given configuration.

On a bounded chart the density of $\omega_A$ has bounded $L^{p_*/2}$ norm. Choose a scale $r$ so that its absolute integral on any $m+1$ balls of radius $2r$ is below $1/8$. If $m+1$ atoms lie within $r/2$ of $C$, a factor at scale $r$ vanishes with a strict margin. Otherwise all scales below $r/4$ give ones. Thus the product on this chart is finite. Only the signed measure is differentiated in \eqref{detector}, giving the claimed smoothness and bounds.
\end{proof}

We allow restrictions to parameter faces, the interface identifications of \Cref{forget}, and orthogonal identifications of copies on a parameter piece. Any unused summands must be uncut invertible linear factors, and every composite around a loop must be the identity on the remaining summands. These conditions will hold for the identifications in \Cref{sec:diagonal}.

\begin{proposition}\label[proposition]{regular}
For the problems of \Cref{sec:stabilize,sec:balls} there are arbitrarily small equivariant perturbations of the monopole equations and finite-dimensional constraints near the graph, vanishing at remaining charge zero, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item They satisfy the estimates and continuity of \Cref{compact}. They are smooth in fixed coordinates on each open parameter piece and multiplicity stratum, with compact field derivatives into the equation targets.
\item All free strata are regular, including prescribed face restrictions. The augmented equations can be kept unchanged at $\zeta=0$, with the $J$ constraint perturbed separately. Independent factors can be made transverse over common parameters.
\item Compatible regular perturbations may be prescribed on boundary faces. The perturbations respect the identifications above. Their values and field derivatives extend continuously to the boundary in incident coordinates, the latter in operator norm. The free quotient satisfies \Cref{Stokes} at regular codimension-one parameter faces.
\end{enumerate}
\end{proposition}

\begin{proof}
We construct local sections simultaneously on the ideal levels. After establishing transversality on open parameter pieces we extend prescribed sections from their faces. A finite-dimensional reduction at a face then identifies the local boundary degree.

We work with matched fields before imposing the exterior scalar equation. At a configuration with $k>0$ let $D'$ be the union of small disjoint closed balls about its ideal points, strictly inside the framed balls if there are interfaces. The connection slice on the complement has Dirichlet gauge at the outer framing and Neumann condition at $\partial D'$. Without a framing we use \eqref{Neumann} on $\partial D'$ and retain a point of nonvanishing spinor. The outer framing or the retained spinor excludes stabilizers, so the slices exist by invertibility of the gauge Laplacian and the implicit function theorem. Gauge transformations are unrestricted on $\partial D'$, giving independence of bundle identifications there.

A test section starts with a smooth section of a monopole target supported off the interfaces and $D'$, or a vector in a finite-dimensional target. We multiply it by a smooth bump in the slice, the other fields and the parameters, supported in a smaller coordinate ball. Such bumps exist since the $p_*$-th power of the Sobolev norm is smooth for even $p_*$. Transport by gauge and extension by zero across $D'$ give the same prescription on every level whose ideal points lie in $\operatorname{int}D'$. Elsewhere the section is zero.

For initial ideal multiplicity $j'$ we include the cutoffs of \Cref{atomcut} for $m=0$ on a closed collar of $\partial D'$ and $m=j'$ on $D'$. The first makes the extension by zero smooth as a point crosses the boundary. The second gives zero when all charge is ideal, since $j'<\ell$. A sequence in the support has bounded $W^{1,p_*}$ representatives on the retained domain and cannot develop an atom there. If the limit meets the collar the cutoff vanishes nearby. Otherwise the restrictions converge in the slices. At a nonzero limit all nearby atoms are inside $D'$ by weak convergence of $|\mathfrak m_A|$. For $D'=\varnothing$ the restriction bump alone prevents loss of charge on its support and we use the section only on the level without atoms.

The bound \eqref{sourcebound} holds because in the slice the connection is bounded in $C^0$ on the spatial support, and the estimate is covariant. The scalar factors have finite-rank differentials, and differentiating the gauge transformation gives a $W^{2,p_*}$ variation compact into $L^{p_*}$. Average the sections over the circle, acting on both fields and targets.

To see transversality, a nonzero component of a cokernel functional in a monopole target pairs nontrivially with a test away from $D'$ and the interfaces by $L^{p_*}$ duality. Finite-dimensional components are tested directly. A functional supported on the exterior scalar rows alone is excluded by \Cref{linear}. We omit unused invertible summands from the inputs and outputs of the perturbations.

The pairing can be kept nonzero under averaging. Fix its spatial support first. For a prescribed arc about the identity, after shrinking the balls in $D'$ and the slice neighborhood, only that arc can return the restricted point to the neighborhood. Otherwise compactness of gauge transformations on an exhaustion gives a compensating transformation for a point outside the arc. It extends across the punctures by its first-order equation, contradicting freeness. On a fixed smaller retained region containing the support the slice is unique with trivial stabilizer. Gauge changes between close representatives for small angles are therefore close to the identity. Choosing the arc small and then shrinking the neighborhood on the larger region makes the pairing have one sign wherever the bump is positive.

For the augmented equations only the perturbations of $J$ need meet $\zeta=0$. On this cut the exterior equation $\eta=0$ determines $p_0$ and the free strata are already regular, as seen at the start of the proof of \Cref{localformula}. At $k=0$ the augmented differential is onto near the graph, and the stabilized space has only the fixed family by \Cref{control,linear}.

The field charts and the duals of the monopole and finite-dimensional targets are separable. Cover the pairs of a field and a nonzero target functional by open sets on which a test pairs nontrivially with the functional. Taking countable subcovers on all strata gives tests independent of the cokernels of any particular perturbation.

For the coefficient space we use $\ell^1$. To make the sections summable we consider the global source bounds together with the countable family of derivative bounds of each order on bounded field charts over compact exhaustions of the open parameter pieces. For a fixed test these bounds are finite. Indeed $dg=gA-A'g$ bounds the slice transformation in $W^{2,p_*}$ in terms of the two $W^{1,p_*}$ bounds. In the smaller slice ball, differentiation of the slice equation uses a uniformly invertible gauge block. Transport by the transformation at the given point gives the bounds in the original coordinates. For each test the balls of $D'$ are fixed in these coordinates and only finitely many bundle types and multiplicities occur. The other bounds follow from \Cref{atomcut} and the smooth Sobolev cutoffs. For test $i$ make the global bounds and the first $i$ local bounds at most $2^{-i}$. The universal section is smooth on open strata, with compact field derivatives by norm convergence and continuity across levels by uniform control of the tails. For interior tests we also impose decay of the derivatives on bounded sets at parameter faces.

The projection of the transverse universal zero set to the coefficient space is Fredholm by \Cref{linear} and finite dimensionality of the other parameters. The Sard--Smale theorem~\cite[Theorem~(1.3)]{Smale} gives simultaneous regularity on the countably many strata and restrictions. For products use independent coefficients. The universal equations of a stabilized factor are transverse at fixed parameters for $k>0$ and at $k=0$ the family of ideal cycles projects onto the parameters. Thus the same argument applies to their fiber products. A convergent sum of nonnegative averaged bumps positive on a countable cover of the free part gives an invariant radius, smooth on its open strata and zero precisely at the fixed set. Choose levels successively for the products of \Cref{product}.

We next extend prescriptions from faces. A spatial diffeomorphism need not act differentiably in the parameter on a Sobolev space of fixed order. We use one system of spatial coordinates on each closed parameter piece and retain the old coordinates on its faces. Such pieces are obtained from a trivializing cover by taking the regions on which a smooth subordinate function is maximal. Sard's theorem applied to differences of the functions gives transverse ties after small changes of their constant terms, also on existing faces and on the projections of their already specified solution strata.

At weight one restrict the source from the uncut field. At weight zero assemble the pair on the enclosing ball by the first-jet extensions of \Cref{forget}, evaluate the source there and transport it back. This is defined on matched fields before the scalar equation is imposed and is independent of the assembling gauge by covariance. It preserves \eqref{sourcebound} on the framed balls. On intermediate annuli and continuing components the covariant bound gives the piecewise bound in the small representative. The assembling gauges are supported on converging collars and preserve both measures in \eqref{density}. The additional annular contributions converge in $L^1$ by piecewise $W^{1,p_*}$ convergence. There is no interface term on the assembled $W^{1,p_*}$ field. This also describes pullback from the original closed problem at an endpoint. The prescriptions agree on intersections by \Cref{forget}.

In the coordinates of an incident piece the prescribed values and their vertical derivatives are continuous, the latter in operator norm. In fact the spatial pullbacks are strongly continuous and locally bounded on the Sobolev, trace and target spaces and on their duals, by density and change of variables. Composing on either side of a compact operator then gives norm continuity, by uniform convergence on the compact images of unit balls under the operator and its adjoint. The section differentials are compact, also after composition with the vertical derivatives of the assembly maps. The additional derivative of the gauge action multiplies the transported value by a bounded $W^{2,p_*}$ variation, compact into $C^0$. Jet lifts and slices may be taken in the incident coordinates before spatial pullback. Ordered ideal positions are finite-dimensional coordinates on each level.

In the open piece near its boundary choose a locally finite smooth partition of unity on sets of diameter bounded by the distance to the boundary. Associate to each set a boundary point at comparable distance. Evaluate the sections at these fixed boundary parameters on the same field and ideal coordinates and take their weighted sum, cutting it off away from the boundary. The fixed domains contain the marks for nearby parameters. The construction preserves the bounds and is smooth in the open piece. Along a sequence tending to a face all associated boundary parameters with nonzero weights have the same limit. The transported connections converge off the limiting atoms, and both measures pull back exactly under the bundle identifications even when the metrics differ. Thus every selected section tends to the prescribed value, uniformly in the selection by the sequential criterion. This also proves continuity for loss of charge in the interior, and the preceding norm argument gives continuity of the vertical derivatives at fixed level.

Induct on face dimension, extending first and then adding interior tests. On identified pieces use one representative and transport its sections. Unused summands are omitted, including when the number of summands decreases on a face. The loop condition makes transport independent of the identification. At faces that forget parameters the sections are pulled back and those parameters are free. Only finitely many extensions are needed, and the charge-zero equations and their linearization stay unchanged.

Finally consider a free solution on a codimension-one face with parameters $s$ and equations $A_s(f)=0$, including the auxiliary variables in $f$. Choose a local circle slice $l_s(f)=0$ and functions $K_s$ giving coordinates on the vertical kernel in this slice. Let $G_i$, $1\leq i\leq e$, span a complement to the vertical range there. By the scalar submersion and the orbit direction in the kernel they can be taken with zero scalar component and compact vertical derivatives, using spatial tests in local gauges.

The derivative in $(f,\mathbf b)$ at the solution with $\mathbf b=0$ is then invertible for the system
\[
 A_s(f)+\sum_{i=1}^e b_i G_i(s,f)=0,\qquad
 l_s(f)=0,\qquad K_s(f)=y .
\]
The resulting equation $\mathbf b(s,y)=0$ is transverse by face regularity.

Pull back the functions $l_s,K_s$ on the assembled field and transport the sections $G_i$ as for the sources. At weight zero the intermediate scalar equations still determine the gauge representative for $\mathbf b\ne0$, since $G_i$ have zero scalar component. The extra derivative is the invertible block of \Cref{forget}. At weight one the field is uncut, and unused summands are invertible. Thus the pulled-back system has invertible vertical derivative and gives exactly the same reduced map $\mathbf b(s,y)$ on a neighborhood in the face, including away from its zero set.

Extend these auxiliary data into the incident piece by the same partition of unity. The derivatives to finite-dimensional spaces are compact, and the slice remains transverse by continuity of its derivative and the orbit generator. The implicit function theorem with continuous parameters gives $\mathbf b(t,s,y)$ for inward coordinate $t\geq0$. It is continuous at the face, smooth for $t>0$ and restricts to the smooth transverse map in the face coordinates. The slice identifies its zero set locally with the free quotient. By \Cref{forget} its orientation is the face orientation with the parameter boundary sign, as required in \Cref{Stokes}.
\end{proof}

\subsection{Changing the balls}

Where two choices of balls meet, we pass from one to the other by retaining both interfaces and varying the outer weight from zero to one as in \Cref{fig:balls}. For several simultaneous choices we use a cube of weights. Its orientation determines which faces cancel.

\begin{proposition}\label[proposition]{varyballs}
Let $B$ be a compact oriented parameter manifold, possibly with corners, with exterior data as in \Cref{sec:balls}. Suppose that near any cluster of sufficiently close marks the assigned vectors are equal or orthogonal, the full equations hold in the distinct directions, and each mark contributes one unit of charge to its direction. If the marks are grouped into blocks, sufficiently close marks of one block must have the same vector. Then the link pairing with the graph class is independent of the sufficiently small balls and regular perturbations. It satisfies the boundary formula with prescribed ends and is natural for smooth submersions. For independent copies of the original stabilized equations it agrees with the pairing computed without interfaces.
\end{proposition}
\begin{proof}
For small $r_0$ cover the marks by disjoint balls of diameter at most $C_\ell r_0$ with margin at least $r_0$ about each mark. Start with balls of radius $2r_0$ and merge any two whose doubles meet, keeping margin $r_0$. At most $\ell-1$ mergers, each increasing radii by a bounded factor, suffice. The same coordinate balls work on a parameter neighborhood. Choose $\dim B+1$ scales with each diameter bound smaller than the next margin. All balls and collars lie where the full equations hold in the directions of their marks.

Use the open vertex stars of a fine barycentric subdivision of $B$, assigning scales by the dimension of the original simplex. Stars of equal scale are disjoint, and each star lies in a neighborhood for its assigned system by the Lebesgue number lemma. Subordinate bumps $\phi_i$ have positive maximum everywhere. Small changes of their constants give transverse ties on all faces and chart boundaries without leaving the chosen neighborhoods. Thus systems attaining a simultaneous maximum are nested by scale, and each list is the set of distinct directions of its marks.

For a list $I=(i_0,\ldots,i_a)$ of simultaneous maxima in increasing scale, put
\[
 R_I=\{b'\in B:\phi_i(b')=\max_j\phi_j(b')\text{ for all }i\in I\}.
\]
When nonempty this is a manifold with corners of codimension $a$. Over it we use
\begin{equation}\label{cube}
 R_I\times [0,1]^a,\qquad (\lambda_1,\ldots,\lambda_a)\in[0,1]^a .
\end{equation}
We impose \eqref{inner} at $i_0$ and \eqref{transmit} with weight $\lambda_j$ at $i_j$ for $1\leq j\leq a$.

The orientation of $R_I$ puts the normals $\phi_{i_j}-\phi_{i_0}$ first in increasing order. We replace these normals by simplex coordinates $t_1,\ldots,t_a$ via
\begin{equation}\label{cubeorient}
 t_0=\prod_{j=1}^a\lambda_j,\qquad
 t_j=(1-\lambda_j)\prod_{k>j}\lambda_k .
\end{equation}
Equation~\eqref{cubeorient} identifies the open cube with the open simplex and orients \eqref{cube}. The first case in which a whole edge contracts is shown in \Cref{weightsfig}.

\begin{figure}[htbp]
\centering
\includegraphics{interface-weights.pdf}
\caption{The change of parameters for three systems of balls. The dashed segments have constant $\lambda_1$ and the horizontal segments constant $\lambda_2$. The heavy edge $\lambda_2=0$ contracts to the vertex $i_2$, where only the outermost system remains.}
\label{weightsfig}
\end{figure}

The face $\lambda_j=1$ omits $i_j$ and the face $\lambda_1=0$ omits $i_0$. They map to $t_j=0$ and $t_0=0$ respectively, each attached to a shorter system restricted to one additional tie. The outward simplex normal $-\partial_{t_j}$ is opposite to the outward direction of increasing the missing difference of maxima. Changing the initial index changes both orientations by the same permutation sign. At $\lambda_j=0$ with $j>1$ all earlier interfaces and their weights disappear, giving the shorter system restricted to $j$ additional ties.

The parameter faces and spatial charts of \Cref{regular} refine the loci of simultaneous maxima in $B$. Each chart works over a whole cube since the domain isotopies are independent of the weights and the traces split for all weights. For each open stratum $P_0$ and nonempty sublist $J_0$ of its maximal indices the corresponding piece has dimension
\[
 \dim P_0+|J_0|-1.
\]
The same sublist is available on each boundary of $P_0$. A unit weight deletes one index and a zero weight retains the list starting at that index. Each prescription therefore comes from lower dimension, compatibly by \Cref{forget}. This gives the induction of \Cref{regular}, including all further ties on the shorter lists.

After identification, a face forgetting $j-1$ weights has dimension at most the top dimension minus $j$ by transversality on the restriction. Loss of $j'>0$ units on the free part costs at least $2j'$ dimensions, and taking the circle quotient subtracts one on every free piece. Thus only the ordinary faces, with the signs above and the degree calculation of \Cref{regular}, enter \Cref{Stokes}.

The parameter quotient records the point in $B$ and the positive simplex coordinates with their indices. Over a vanishing partial sum the deleted weights form a compact cube, with intermediate gauge representatives determined uniquely for each weight. The equivalence relation on solution germs is closed near the graph. For a convergent sequence of identified pairs, pass to a subsequence with the same two pieces and the same deletions. Their maps are continuous and further deletions at the limit compose with them. Choose neighborhoods representing the finitely many face maps at the compact graphs and shrink on faces so that images and all lifts over the compact cubes lie inside these neighborhoods. Restricting the relation to closed neighborhoods there and deleting the image of the artificial boundaries gives a locally compact metrizable quotient near the graph. Its projection to $B$ pulls back the position graph class on the fixed set. This proves the trace and boundary assertions.

To compare two choices, choose a third with diameters smaller than the margins of both. Compare each to the third on $B\times[0,1]$ using the union of their functions, lowering either collection by a common offset at the opposite end. Within a collection simultaneous maxima still coexist for the original functions. Small general position changes in the interior preserve nesting by the strict margins. End charts extend over collars, and their walls continue by extending the defining functions. To terminate a family of chart regions lower its maximum below a new family, treating the ties as chart faces with identical equations. The boundary formula gives independence, also for changes of perturbations with fixed systems. Under a submersion the tie strata and \eqref{cube} pull back, so \Cref{independent} applies.

For an uncut copy, \Cref{scalar} and the implicit function theorem give a unique nearby exterior gauge satisfying the scalar and normal conditions. The exterior has nonzero spinor or the framing used below. Collar extensions give the inner representatives, whose bundle numbers are fixed by the marks and ideal points. Conversely the first-jet construction of \Cref{forget} recovers the uncut gauge class. Hence the equations with pulled-back perturbations give the pullback of the original solution space to \eqref{cube}, with the same orientation. Choose ties transverse to the original strata or regularize simultaneously on their restrictions. On the original space a top class has a representative off the lower-dimensional inverse image of the ties. There is just one system there, so the projection preserves the trace. This applies also to independent copies with a common circle.
\end{proof}

\section{Localization on the small diagonal}\label{sec:diagonal}

To prove \Cref{local} we need the terms of \eqref{cumulant} to cancel also on the boundary of a tube about the diagonal. We will identify the equations for different partitions there, together with a common class representing the position constraint.

\subsection{Partitions and separated points}

For $\ell\geq2$ take the closed tubular neighborhood $D$ of the small diagonal given by $c_0=x_1$ and
\[
 x_i=\exp_{c_0}(\delta_0 y_i),\qquad y_1=0,\qquad
 \sum_{i>1}|y_i|^2\leq1 .
\]
The chart extends to a larger disk bundle. Suppress the $M$ coordinate. We use the data of \Cref{control} on the whole ordered product. Choosing $\delta_0$ afterwards ensures that over $D$ these data are supported outside a larger ball about $c_0$.

We construct unit vectors which agree at nearby marks and lie in orthogonal subspaces for separated groups. Near $D$ write $d_{ij}=|y_i-y_j|$. Farther out use the Riemannian distances divided by $\delta_0$. Interpolate the squared distances in the larger tube and truncate smoothly above the range in use. Below truncation the two distances are uniformly comparable. Choose positive thresholds in three successively larger ranges $a_{ij},b_{ij},c_{ij}$, all small. For each partition $\alpha\in\Pi_\ell$ take a product of smooth one-sided cutoffs positive precisely when
\[
 d_{ij}>a_{ij}\ \text{across blocks},\qquad
 d_{ij}<b_{ij}\ \text{within blocks}.
\]
Normalize these products to functions $f_\alpha\geq0$ with $\sum_\alpha f_\alpha^2=1$. Indeed the components obtained by joining marks within $\max a_{ij}$ have diameters below $\min b_{ij}$ if the ranges are sufficiently separated. Close marks therefore belong to the same block on the closed support of every contributing $f_\alpha$. For a partition $\rho$ with at least two blocks set
\[
 B_\rho=\{d_{ij}\geq c_{ij}\ \text{across blocks of }\rho\}.
\]
Near $B_\rho$, every contributing $\alpha$ refines $\rho$. The $B_\rho$ cover the complement of the interior of $D$, including $\partial D$. Otherwise the graph joining marks within $\max c_{ij}$ would be connected, placing every mark within $C\ell\delta_0\max c_{ij}$ of $x_1$. Choose this bound below $\delta_0/\sqrt{\ell}$. By Sard's theorem for the finite sublists of squared distances, all threshold equalities may be taken transverse, also on $\partial D$. On $D$ choose them once in the orthogonally invariant Euclidean model. Outside a collar of $D$ small perturbations of the defining functions preserve the strict margins.

Use these equalities as faces in \Cref{regular,varyballs}. Take spatial cutoffs $\beta_i$ equal to one near each mark, radial about $y_i$ on $D$, with supports so small that overlapping supports force the marks into the same block on every contributing support. Balls and collars in \Cref{varyballs} lie where every cutoff for their marks is one. Only marks in that same block can have support meeting such a ball. Use still smaller neighborhoods for the graph constraints.

Let $V_0$ have orthonormal basis $e_0$ and $e_{\alpha,A}$ for $\alpha\in\Pi_\ell$, $A\in\alpha$. Write $\alpha(i)$ for the block containing $i$ and put
\begin{equation}\label{vectors}
 v_i=\sum_\alpha f_\alpha e_{\alpha,\alpha(i)},\qquad
 v_i(\theta)=\cos\theta\,e_0+\sin\theta\,v_i,\qquad
 0\leq\theta\leq\pi/2 .
\end{equation}
These are unit vectors and coincide at sufficiently close marks. Over $B_\rho$ the $v_i$ from different blocks of $\rho$ belong to orthogonal coordinate subspaces.

For $\pi\in\Pi_\ell$ let $b(i)=\min\pi(i)$ index the block containing $i$. Tensor the exterior problem \eqref{invert} by $\R^\ell\otimes V_0$. With $e_b$ the standard basis vectors of $\R^\ell$, assign to mark $i$ the direction
\[
 w_i(\theta)=e_{b(i)}\otimes v_i(\theta).
\]
Each block meeting a ball thus gives one direction there, with charge equal to the number of its marks in the ball. In place of \eqref{nonlinear} we use
\begin{equation}\label{rotation}
 \sum_i \beta_i
  \prod_{\substack{j<i\\ b(j)=b(i)}}(1-\beta_j)\,
       w_i(\theta) \mathcal Q\big(\pair{w_i(\theta)}{f}\big).
\end{equation}
For overlapping cutoffs from a single block the directions coincide. The combined coefficient is $1-\prod_i(1-\beta_i)$ over the block, hence equals one on the required balls and collars. Distinct blocks give orthogonal directions even at coincident positions. Thus \eqref{rotation} satisfies the conditions of \Cref{varyballs}.

\begin{lemma}\label[lemma]{rotate}
For each $\pi$ the problem \eqref{rotation} at the endpoint $\cos\theta=0$ of \eqref{vectors} computes $\prod_{S\in\pi} I_S$.
\end{lemma}
\begin{proof}
Initially the $e_0$ copy for each block carries the stabilized equations and every other copy carries the invertible linear equations. By \Cref{independent} each block can use the exterior data chosen on all the marks. \Cref{regular} gives transversality over the common parameters and their prescribed faces, so \Cref{product,varyballs} give the product class.

On the exterior we interpolate the sources and constraints to their linearizations and apply the cutoffs of \eqref{rotation} at $\theta=0$. This does not change the scalar equation, the linearization \eqref{invert}, or the equations on the balls in their listed directions. Unlisted components continue through the balls. Varying $\theta$ now gives the assertion by the boundary formula of \Cref{varyballs}.
\end{proof}

At this endpoint the equations above $B_\rho$ depend on $\pi$ only through the meet $\pi\wedge\rho$, the partition into nonempty block intersections. To compare two systems, suppose
\begin{equation}\label{meet}
 \pi\wedge\rho=\pi'\wedge\rho .
\end{equation}
For each $(\alpha,A)$ with $f_\alpha>0$, $A$ lies in a block of $\rho$. Send the first index $b(i)$ in the coordinate $(b(i),\alpha,A)$ to $\min\pi'(i)$ for every $i\in A$. By \eqref{meet} this is a well-defined bijection on the indices present. Extend it to a permutation of the remaining indices. It intertwines the linear operators and takes each $w_i$ to $w_i'$. Overlapping spatial cutoffs lie within one block of $\rho$, where both partitions induce the same grouping. Thus \eqref{rotation}, the framed bundles, the boundary conditions and the ideal data agree.

In \Cref{fig:meet} the blocks of $\rho$ are $\{1,2,3\}$ and $\{4,5\}$. From left to right the common index $b(4)=b(5)$ takes the values $1$, $3$ and $4$. In the coordinates with $A\subseteq\{4,5\}$, the transpositions $(1\,4)$ and $(3\,4)$ of the first index identify the first and second problems with the third, respectively. The coordinates over $\{1,2,3\}$ stay fixed.

On each open parameter piece the coordinates in use are precisely the triples $(b(i),\alpha,A)$ with $i\in A$ and $f_\alpha>0$. Their set can only decrease at a face. The permutations follow each mark, so a loop acts trivially on this set. All other coordinates, including $e_0$, carry invertible linear equations with zero solution. By \Cref{regular} the final perturbations can be taken equal under these identifications and prescribed as endpoints in \Cref{rotate}. The identifications preserve orientation by \Cref{orient} and even dimensionality of the position factors.

\begin{lemma}\label[lemma]{cancel}
The left hand side of \eqref{cumulant} is determined by its weighted pairing over $M\times D$. This pairing is invariant under deformations respecting the identifications on $M\times\partial D$. It depends on a test class on $M\times D$ only through its restriction to the zero section.
\end{lemma}
\begin{proof}
We first construct a single integrand on the identified spaces. Before passing to the cubes \eqref{cube}, the positions for $\pi$ lie near the graph in
\[
 B\times\prod_{S\in\pi}\SymX{|S|}.
\]
The position neighborhood consists of cycles whose points admit a matching within a small distance of the marks. No matching is chosen. Over $B_\rho$ the proximity neighborhoods from different blocks of $\rho$ are disjoint. Separating the cycle by these blocks and reassembling it for $\pi'$ gives the identification \eqref{meet}. The destination of a point is independent of its matching, since two marks with intersecting neighborhoods belong to the same block for every separation in use. These maps therefore agree under composition. Take common closed matching neighborhoods and smaller interiors.

Each piece embeds in the quotient by these identifications, since loops fix the positions. Its intersection with a union of other pieces lies over a finite union of intersections of closed parameter regions, homeomorphic to a finite polyhedron by transversality. The graph Thom classes agree there by the fiber orientation. The relative groups below degree $4\ell$ vanish by \Cref{sec:ends}. Mayer--Vietoris for the closed cover thus glues these classes uniquely in degree $4\ell$, taking the direct limit over shrinking graph neighborhoods for supports.

Pull this class to the fixed families over \eqref{cube} and identify the solution germs by the same permutations. The relation is closed near the graph. Indeed a chain can be shortened to one without repeated partitions, since every loop fixes the coordinates in use and the other fields are zero. There are finitely many such chains, further coordinates can vanish on a face, and the permutations commute with interface removal. The compact-neighborhood argument of \Cref{varyballs} gives a Hausdorff quotient there. The circle still acts freely off the fixed family, since no loop can identify a point with a distinct translate. On this quotient extend the common graph class by continuity and use a common radius, circle class and parameter class. The individual integrands are pullbacks of one compactly supported class.

By Weisner's identity~\cite[p.~351, Corollary~\textup{(b)}]{Rota}, for any proper $\rho$ and $\eta_0\leq\rho$,
\begin{equation}\label{mobius}
 \sum_{\pi:\ \pi\wedge\rho=\eta_0}m(\pi)=0 .
\end{equation}
For $\rho$ as in \Cref{fig:meet} and $\eta_0=\{\{1,2\},\{3\},\{4,5\}\}$, the three partitions in the figure exhaust the sum, giving $-1-1+2=0$.

A top class lifts off the lower-dimensional strata and codimension-one faces by the dimension bound. In the wall decomposition, including the cubes above ties, each open top piece has a constant equivalence relation on partitions. Outside $D$ at least one separation $\rho$ is available. Every equivalence class is a union of fibers of $\pi\mapsto\pi\wedge\rho$ and has total weight zero by \eqref{mobius}. Its integral vanishes.

Over $D$ lift the top class relative to the side, whose dimension is strictly smaller. Two lifts differ by a connecting class from the side. Its weighted boundary integral is zero by the same argument, since the $B_\rho$ also cover $\partial D$. Internal faces cancel by \Cref{Stokes}. Applying the boundary formula to a deformation leaves only the two ends with opposite signs. This argument uses only the test class over $D$, which retracts onto the zero section.
\end{proof}

\subsection{Comparison with the four-sphere}

The remaining problem is local over $D$. For $\ell=1$ there are no disk variables and no side. A cutoff of the background may destroy the identity $\LD T=0$ needed in \Cref{linear}. We correct the linearization on an annulus before exchanging the two exterior problems.

\begin{lemma}\label[lemma]{flatten}
The exterior data over $M\times X$ admit a deformation through invertible problems satisfying the conditions of \Cref{sec:balls}. On a fixed ball about $c_0$ the reference pair solves the monopole equations throughout. At the endpoint the metric there is round, the twisting connections are flat, the spinor is zero and the equations are unperturbed. The deformation is equivariant under changes of spin and line frames at $c_0$.
\end{lemma}
\begin{proof}
In the sources and constraints of \Cref{control} we first contract the $y_i$ to zero. The background operator is independent of the marks and \eqref{invert} remains invertible. Since the added maps were chosen on the whole ordered product, we may take a radius $2r_0$ disjoint from their supports and then choose the tube and the supports of the $\beta_i$ inside the ball of radius $r_0$.

In normal coordinates and radial frames on this last ball, the deformation for $1\geq\lambda\geq0$ is
\[
 g(\lambda y),\qquad \lambda A(\lambda y),\qquad \lambda\Phi(\lambda y),
\]
with the same convention for both twisting connections. The zeroth order Dirac perturbation scales by $\lambda$ and $\tau$ pulls back without a factor. Both equations scale by $\lambda^2$. At $\lambda=0$ the flat connections and zero spinor remain a solution as we change the Euclidean metric to the round one in stereographic coordinates agreeing at the center and change $\tau$ to the identity.

A radial cutoff interpolates to the original data on $A_{r_0}=\{r_0<|y|<2r_0\}$. We identify orthonormal frames by the positive symmetric isomorphism. The change of metric is $O(r_0^2)$, that of its first derivatives $O(r_0)$, and the twisting forms are $O(r_0)$ by radial gauge. The spinor and the zeroth order coefficients of the linearization stay bounded. The derivative of the spinor cutoff, however, can give an error of order $1/r_0$ in the equation.

Write $T'$ and $\LD'$ for the new gauge action and linearization. By gauge covariance $\LD'T'\xi$ is the infinitesimal action on the error, hence multiplication by a coefficient supported on $A_{r_0}$ and bounded by $C/r_0$. To cancel it we recover $\xi$ there from $T'\xi$ using only fields outside the inner ball. On the exterior of a fixed larger concentric ball the Neumann projection of \Cref{control} recovers the gauge potential. Compactness allows the larger radius to be chosen uniformly with nonzero spinor somewhere on this exterior. From a shell in that region we integrate the negative radial component of the connection variation inwards along rays, averaging the starting radius against a smooth weight of integral one. The twisting connections have zero radial component up to the shell, so the resulting map $R$ satisfies $RT'\xi=\xi$ on $A_{r_0}$. For fixed $r_0$ it is bounded on $W^{1,p_*}$. Uniformly as $r_0$ decreases,
\begin{equation}\label{Rest}
 \|Rf\|_{L^2(A_{r_0})}
   \le C r_0^2(1+|\log r_0|^{3/4})\|f\|_{W^{1,2}} .
\end{equation}
Indeed H\"older's inequality on each ray bounds the integral by the $L^4(t^3dt)$ norm of the connection variation times $(\int_{r_0}^{C}dt/t)^{3/4}$. Integration in angle, the bounded Neumann projection and $W^{1,2}\subset L^4$ give \eqref{Rest}.

We replace $\LD'$ by $\LD'-(\LD'T')R$. This operator annihilates $T'$ and agrees with $\LD'$ on the inner ball. The constraints still kill gauge variations by their exterior support. By \eqref{Rest} the correction tends to zero from $W^{1,2}$ to $L^2$. The other changes, including that of $(T')^*$, are small in this norm by the metric estimates and the $L^4$ embedding on the shrinking support. The initial isomorphisms \eqref{invert} have uniformly bounded inverses also at exponent two by elliptic regularity and the construction of the constraints. Thus the deformed operators remain invertible for small $r_0$.

For fixed $r_0$ the Neumann projection and radial integral are bounded on $W^{1,s}$ for $2\leq s\leq p_*$. The correction is compact into $L^{p_*}$ and supported away from all interfaces. First order elliptic regularity and Sobolev embedding therefore improve a $W^{1,2}$ solution with $L^{p_*}$ data to $W^{1,p_*}$. The exterior spinor still gives trivial kernel for the scalar problem. All choices commute with changes of the initial frames.
\end{proof}

\begin{proof}[Proof of \Cref{local}]
By \Cref{flatten} the equations on a ball in $X$ agree with those on a ball about the north pole of $S^4$. On the sphere we use the spin bundle with the scalar action from the $\Spinc$ frame at $c_0$ and two trivial twisting lines with the prescribed actions at that point. To retain a framing at the south pole in the presence of the constant stabilizer, adjoin a variable $b_0\in\frsu(2)$ and take
\[
 T_S\xi=\left(-d\xi,0,\int_{S^4}\zeta_0\,\xi\right)
\]
for a smooth rotation invariant density $\zeta_0$ of integral one supported near the south pole. Only the scalar equation $T_S^*(a,\phi,b_0)=0$ involves $b_0$. Integration determines it. The remaining $d^*\oplus d^+$ is invertible onto mean-zero scalars and self-dual forms since $H^1(S^4)=H^+(S^4)=0$, and the spin Dirac operator is invertible by positive scalar curvature. The last coordinate of $T_S$ supplies the positive term in the exterior scalar operator. The effective circle acts by conjugation on adjoint variables and with weight one on the second spinor.

In the direct sum of the systems on $X$ and $S^4$, with the same space of copies for each, we rotate every final direction $w_i$ to the sphere summand through
\[
 (\cos\theta\,w_i,\sin\theta\,w_i).
\]
The cutoffs in \eqref{rotation} are supported in the common ball, where the two quadratic remainders agree. A listed direction there carries the framed boundary problem of \Cref{interfaces}, while its orthogonal complement extends through the ball. Outside the common ball the summands remain separate. The permutations in \eqref{meet} act on both systems at once. By \Cref{regular} we can omit the unused summands from the arguments and values of the perturbations at either endpoint. Those summands then have only the zero solution. Thus \Cref{cancel} identifies the pairing on $X$ with the one on the sphere. For a single mark the same rotation uses just one copy on each manifold, with no side identifications.

Over $C=M\times X$ the sphere is the one-point compactification of the oriented tangent four-plane. Tensoring $W_0$ by $N$ and the twisting bundle by $N^{-1}$ leaves the spinor pair and adjoint bundle unchanged. The frame data are therefore $W_{\s}$, the line $L$ of class $\Lambda-K$ and the phase line $\U$ from $M$. Their structure group is
\[
 G=\Spinc(4)\times U(1)\times U(1).
\]
The spin group acts by lifted rotations fixing the poles and the central scalar acts on spinors. The first line acts on the second summand. The phase acts with weights $1,-1$ on the two summands and by conjugation on connections.

This action descends to the framed quotients at every charge. A frame change transports the ball and its boundary identification. The relative second Chern number is unchanged, so a framed isomorphism to the chosen model exists. Local choices follow by lifting an isotopy on a collar and using parallel transport for the spatial isotopy. Two choices differ by framed gauge. Hence the cocycle law holds on the quotient and on its equation bundles. The action commutes with the effective circle and preserves the relative orientation by \Cref{orient}.

We can now use any principal $G$ bundle over a closed oriented manifold $C$, with the disk of $\ell-1$ vectors in the associated four-plane bundle. A homotopy of the spherical charts and cutoffs preserves the identifications on the side, so one common choice of scale suffices. Pairing the coefficient of $u^{-j-1}$ over this disk with classes from $C$ defines by duality a class of degree
\[
 2(j+1-\ell)-4(\ell-1)=2(j+3-3\ell).
\]
For $C=M\times X$, \Cref{cancel} restricts every test class from the ordered product to $C$. This gives exactly the diagonal pushforward in \eqref{cumulant}, with the orientation given by $x_1$ followed by the remaining coordinates in order.

The resulting class commutes with pullback by smooth submersions. Indeed \Cref{varyballs} applies to the common relative pairing, integrating the test class first on the submersion fibers. The ambiguity of relative lifts on the side disappears by \eqref{mobius}, and the orientation is the base orientation followed by the same relative orientation.

This naturality suffices for universality. For a faithful orthogonal representation of $G$ let $E_N$ be the Stiefel manifold of isometric embeddings of the representation space in $\R^N$. It is arbitrarily highly connected for large $N$, with a free action of the connected group $G$. For a principal bundle $P_C$ the projections
\[
 C\ \longleftarrow\ (P_C\times E_N)/G\ \longrightarrow\ E_N/G
\]
are smooth submersions of oriented manifolds with isomorphic pullbacks of the principal bundles. In the prescribed degree the left pullback is injective for large $N$ by connectivity of its fiber, and $E_N/G$ computes the cohomology of $BG$. Thus a single class on $BG$ gives all the pairings. Rationally the finite central quotient defining $\Spinc(4)$ leaves the polynomial generators $e,p_1$ and the determinant class. Together with the two lines these give $e(TX),p_1(TX),K,\Lambda-K,U$, as claimed.

For $J_{1,0}$ the base is a point and the mark is the north pole. We deform the nonlinear cutoff to one on the sphere without changing the linearization. Integrating the exterior scalar equation gives $b_0=0$ by the Neumann condition. For nested interfaces the weights of \Cref{scalar} give the same integral since they equal one on the support of $\zeta_0$. We obtain the monopole equations modulo gauge based at the south pole. Indeed the exterior Neumann Laplacian has kernel the constants and image the mean-zero functions. Prescribing the gauge at the south pole removes the kernel, giving a unique small Coulomb representative.

The Weitzenb\"ock formula on the round sphere forces the spinor to vanish. For charge one the framed instanton space near the mark is parametrized by the center and the cone on $\SO(3)$, with scale the cone coordinate~\cite[(3.21)--(3.24)]{FLone}. The vertex over each center is the ideal solution with that center. At positive scale the instanton equation is regular by the curvature formula for self-dual forms. The positive Dirac operator has zero kernel and cokernel the complex line
\begin{equation}\label{cokerline}
 \SU(2)\times_{\{\pm1\}}\C\longrightarrow\SO(3)
\end{equation}
at fixed center and scale~\cite[(3.65)--(3.66)]{FLone}.

To evaluate \eqref{radial} on this family we take a small closed ball $D_1$ of centers about the mark and an interval $[s_1,s_2]$ of small positive scales. Consider regular perturbations tending to zero as in \Cref{regular}. Compactness holds over the convergent sequence with its limit since the estimates are uniform and the added sources tend uniformly to zero. On a compact neighborhood in this family the center coordinates and scale extend from the unperturbed family and the fixed sets by the extension theorem for real functions. Taking the absolute value of the extended scale and adding the distance to the closed set of extension makes it positive off the fixed sets.

The local point class in the interior of $D_1$ and the interval class supported in $(s_1,s_2)$ represent the position and radial factors, with $s_2$ small enough to avoid the outer frontier over the position support. For sufficiently small perturbations all contributing zeros lie near the compact positive-scale family over $D_1\times[s_1,s_2]$, since any limit on these supports belongs to it. Here we may use center and scale from a smooth tubular projection. Straight interpolation in a slightly larger chart preserves the supports away from its frontier.

On this compact part of the free quotient the kernel is tangent to the instanton family and the cokernel is \eqref{cokerline} modulo the circle. The inverse on complements of the kernels is uniformly bounded and the perturbations tend to zero in $C^1$ there. Projecting to the image and applying the implicit function theorem in the normal bundle reduces the equation to a section of the cokernel line with its determinant orientation. By \eqref{Euler} the two supports fix the center and the scale with local degree one. It remains to integrate the Euler class on the quotient of the framing space.

In \eqref{cokerline} the action of $t=z^2$ lifts to
\[
 (g,\xi)\longmapsto\big(\diag(z^{-1},z)g,\ z\xi\big).
\]
Changing $z$ to $-z$ gives the same point since $(g,\xi)\sim(-g,-\xi)$. The quotient line corresponds to a primitive character of the Hopf fibration $\SU(2)\to S^2$. Its Chern number has absolute value one, proving $|J_{1,0}|=1$.
\end{proof}

\section{Evaluation of the link identities}\label{sec:evaluate}

For $d,n$ as in \eqref{indices} take $z=x^m h^{\delta-2m}$ with $d\leq\delta\leq d+n-1$ and $0\leq2m\leq\delta$. Then $j=d+n-1-\delta$ gives $\deg(\mu(z)\nu^j)=2d+2n-2$. Applying \eqref{sumlinks} with \Cref{asdtrace,localformula} yields
\begin{equation}\label{master}
 0=\mathbf1_{\delta=d}\,2^{n-1}D_X^w(z)
 +\sum_{\s}\frac{\epsilon(w,K_{\s})}{\ell!}
  \int_{M_{\s}\times X^\ell}
     [u^{-1}]\ u^j P_z(u)\,e_u(N_{\s})^{-1}I_\ell(u),
\end{equation}
where $\s$ runs over the nonempty fixed sets of \eqref{fixed}, with $\ell$ determined by $\s$. The radial orientation points away from each fixed set.

\begin{proof}[Proof of \Cref{poly}]
For a block $S$ write $J_S$ for the diagonal pushforward on the right of \eqref{cumulant} in the factors indexed by $S$. M\"obius inversion on the partition lattice~\cite[\S7]{Rota} gives
\begin{equation}\label{exponential}
 I_\ell=\sum_{\pi\in\Pi_\ell}\ \prod_{S\in\pi} J_S .
\end{equation}
The empty product is one. The diagonals for disjoint blocks are transverse, so the term for $\pi$ is a pushforward from $M_{\s}\times X^{|\pi|}$. On this product $S_\ell(h)$ restricts to the sum of the classes $\PD(h)$ on the surviving factors weighted by their block sizes, and likewise for $S_\ell(x)$. By \Cref{local}, integration over each copy of $X$ uses only
\[
 \int_X e(TX)=\chi,\quad \int_X p_1(TX)=3\sigma,\quad
 \int_X\PD(x)=1,
 \qquad
 K^2,\ K\Lambda,\ \Lambda^2,\ Kh,\ \Lambda h,\ Q(h).
\]
In particular a factor contributes at most one power of $Q(h)$, from two surface insertions. By \eqref{restr}, \eqref{normalindex} and \Cref{local} the remaining classes are powers of $U$. The coefficients are the same on every component of $M_{\s}$, so we integrate $U^{b_{\s}}$ over the entire moduli space. By \eqref{abelianpair} and~\cite[Theorem~1.2]{HLW} this gives zero for $b_{\s}>0$ and $\SW_X(\s)$ for $b_{\s}=0$.

For a nonzero contribution we thus have $K^2=s_X$ and
\begin{equation}\label{ell}
 \ell=q+\frac{d-c+v-2K\Lambda}{4}
       =n+\frac{d-c-K\Lambda}{2}.
\end{equation}
Since $\sigma=-7q-c$ and $\chi=4q-\sigma$, all other characteristic numbers of $X$ are determined by $q,c$. For $\delta=d$ we divide \eqref{master} by the instanton coefficient and obtain \eqref{equaleq}. Each signed invariant multiplies a polynomial in $Kh,\Lambda h,Q(h)$ homogeneous of degree $d-2m$ in $h$. Its coefficients depend only on $q,c,d,m,v$ and $K\Lambda=4t$. Setting them to zero when \eqref{ell} gives $\ell<0$ or the arguments are inadmissible defines the functions $B_{ijk}(t)$ in part~\ref{equal}.

For part~\ref{over} we take $\Lambda=0$, $n=3$, $d=4q+c-12$ and $\delta=d+2$. Then $j=0$, $\ell=2q-3\geq1$ and the instanton term vanishes. The bound on the powers of $Q(h)$ gives the identity in \eqref{overeq}. To obtain $Q(h)^\ell$ we must retain all $\ell$ factors of $X$ and use two surface insertions on each. Thus only the singleton partition contributes in \eqref{exponential}, with term $J_{1,0}u^{-1}$ at each mark. By \eqref{rindex} the inverse Euler factor on the zero-dimensional $M_{\s}$ is $u^{-(d+n-3\ell)}$. The remaining surface and point factors are $Kh\,u/2$ and $-u^2/4$ by \eqref{restr}. The exponent of $u$ is
\[
 -\ell-(d+n-3\ell)+(\delta-2m-2\ell)+2m=-1 .
\]
Since $|J_{1,0}|=1$ and
\[
 \int_{X^\ell} S_\ell(h)^{2\ell}=\frac{(2\ell)!}{2^\ell}Q(h)^\ell,
\]
we obtain
\[
 |A_\ell|=\frac1{\ell!}\binom{\delta-2m}{2\ell}
 \frac{(2\ell)!}{2^\ell}\,2^{-(\delta-2m-2\ell)}\,4^{-m}
 =2^{\ell-\delta}\frac{(\delta-2m)!}{\ell!\,(c-4-2m)!}.
\]
This proves \Cref{poly} and hence \Cref{main}.
\end{proof}

If one includes the fundamental class in the Donaldson algebra, its insertion measures the instanton number by~\cite[\S2(ii)]{KM}. For $z$ of cohomological degree $2d$ in point and surface classes, $\kappa=(d+3q)/4$ and any polynomial $P$, \Cref{main} therefore gives
\begin{equation}\label{fundamental}
 \begin{aligned}
 D_X^w(P([X])z)&=P(\kappa)\,D_X^w(z),\\
 D_X^w(P([X])x^2z)&=4P(\kappa+1)\,D_X^w(z).
 \end{aligned}
\end{equation}
The shift occurs because $x^2$ adds eight to the degree. For instance, on a K3 surface with complex orientation $D^0(x)=2$ by~\cite[Example~1 in \S1(ii)]{KM}. Thus $D^0([X]x^3)=24$ whereas $4D^0([X]x)=16$.

\section{Basic classes and superconformal simple type}\label{sec:support}

\begin{proof}[Proof of \Cref{support}]
The sign $\epsilon(w,K)$ is constant on each fiber of $K\mapsto\bar K$. Collecting terms in \eqref{witten} therefore gives \eqref{collect} by linear independence of the distinct real exponentials. In degree $a$ the series has coefficient
\[
 \frac{1}{a!}\left(D_X^w(h^a)+\tfrac12D_X^w(xh^a)\right).
\]
The grading $a+2m\equiv-w^2-3q\bmod4$ admits at most one of $m=0,1$. If the series vanishes, both terms therefore vanish. Polarization, the point relation and \eqref{fundamental} give vanishing on the whole Donaldson algebra since $H_1(X;\R)=H_3(X;\R)=0$. The converse follows from the definition of the series.

For each structure with nonzero invariant the adjunction inequality in positive genus follows from~\cite[Theorem~1.1]{OS}. Since $b^+>b_1+1$, the stable cohomotopy invariant maps to the ordinary invariant by~\cite[Theorem~1.1]{BF}. Its nonvanishing excludes a sphere of nonnegative square in a nontorsion class by~\cite[Theorem~2.8]{Yasui}. If $H^2(X;\Z)$ is torsion free, $\s\mapsto\bar K_{\s}$ is injective, as twisting by a line changes the determinant class by twice its first Chern class.

For the projective example we first arrange cancellation between two structures with the same integral determinant, then blow up to make the corresponding real exponent nonzero. In $(\mathbb P^1)^3$ with coordinates $t,u,v$ consider the hypersurface $\widetilde Y$
\begin{equation}\label{surface}
 (u_0^2,u_1^2)
 \left(t_0^6\begin{pmatrix}1&1\\1&2\end{pmatrix}
       +t_1^6\begin{pmatrix}1&2\\3&5\end{pmatrix}\right)
 \binom{v_0^2}{v_1^2}=0.
\end{equation}
Writing $s=t_1^6/t_0^6$, the four matrix entries have distinct simple zeros and the determinant $1+2s-s^2$ has two simple zeros disjoint from them. Away from the coordinate points of $u,v$ both squaring maps are local isomorphisms. A singular point of a fiber then requires the left and right kernels of a rank-one matrix, where the derivative in $s$ is nonzero by simplicity of the determinant zero. At just one coordinate point singularity would require a whole row or column to vanish. At two coordinate points the relevant entry vanishes simply. These exceptional values avoid $0,\infty$, so $\widetilde Y$ is smooth and the fibers at $0,\infty$ are smooth connected curves of bidegree $(2,2)$.

Simultaneously changing the signs of $t_1,u_1,v_1$ acts freely, since none of its eight fixed points in the ambient variety satisfies \eqref{surface}. Write $\pi_0:\widetilde Y\to Y$ for the quotient. The Lefschetz hyperplane theorem gives $\pi_1(\widetilde Y)=1$ by ampleness. Hence $\pi_1(Y)=\Z/2$ and $\Tor H^2(Y;\Z)=\Z/2$. By adjunction $K_{\widetilde Y}=\mathcal O(4,0,0)|_{\widetilde Y}$ and the restriction sequence gives $p_g(\widetilde Y)=5$. The \'etale double cover therefore gives $\chi(\mathcal O_Y)=3$ and $b^+(Y)=5$.

The elliptic fibration on $Y$ over $[t_0^2:t_1^2]$ has reduced double fibers $F_1,F_2$ under the two indicated fibers. Put $D=F_1+F_2$. Both $\pi_0^*F_i$ have class $\mathcal O(1,0,0)|_{\widetilde Y}$, so
\[
 T_0=2D-K_Y\qquad\text{satisfies}\qquad \pi_0^*T_0=0 .
\]
In particular $2T_0=0$. The twist of the complex $\Spinc$ structure by $\mathcal O_Y(D)$ has determinant $T_0$. Brussee's formula~\cite[Proposition~42]{Br} with base genus zero, $\chi(\mathcal O_Y)=3$ and base divisor of degree zero gives an invariant of absolute value one. Conjugation reverses it since $\chi_h(Y)=3$. The conjugate is therefore a different structure with the same integral determinant. Since conjugation twists by the inverse determinant, $T_0\ne0$. These two exhaust the structures over the zero real class, since all such structures differ by torsion twists.

The empty divisor in the same formula gives a nonzero invariant at $-K_Y$, whose real image is nonzero by pullback. No other structure contributes there. Since $b^+>1$, we can choose the perturbation in case~(22) of~\cite[Proposition~27]{Br}. A contributing torsion twist then has a nonzero holomorphic section, forcing the line to be trivial.

On the blowup $X$ of $Y$ at one point, with exceptional class $E$, the blowup formula of \Cref{sec:algebra} gives exactly the two extensions with $+E$ over $\bar E$. They have the single integral determinant $T_0+E$ and opposite invariants. Hence $A_X(\bar E)=0$ while $A_X(-\bar K_Y+\bar E)\ne0$.
\end{proof}

\begin{proof}[Proof of \Cref{superconformal}]
For $c\leq3$ the moment condition is empty and the bound follows from nonempty real support. For $c\geq4$ the one-point blowup has $c(\widetilde X)=c+1\geq5$, so \Cref{moments} gives superconformal simple type on $\widetilde X$. By~\cite[Corollary~1.3]{HLW}, $X$ has Seiberg--Witten simple type. The blowup equivalence of~\cite[Lemma~6.1]{FLsc} thus gives the required vanishing on $X$.

For $B_{\R}(X)\ne\varnothing$ we apply the Vandermonde argument of~\cite[\S8.1]{MMP} to the collected coefficients. Choose one $a_i$ per sign orbit in $B_{\R}(X)$ and take $h$ so that the numbers $(a_i h)^2$ are distinct and $a_i h\ne0$ for $a_i\ne0$. Let $p\in\{0,1\}$ be congruent to $c$ modulo two. By conjugation the members of each nontrivial orbit contribute equally to $M_p(h)$ and the zero exponent occurs only for $p=0$, counted once. Thus each orbit has nonzero contribution $b_i$ to $M_p(h)$ and
\[
 0=M_{2j+p}(h)=\sum_i b_i\big((a_i h)^2\big)^j,\qquad
 0\leq j\leq\lfloor c/2\rfloor-2 .
\]
With $m\leq\lfloor c/2\rfloor-1$ orbits the first $m$ equations would force every $b_i$ to vanish. Each real orbit has a representative in $B(X)$, which gives the other inequality.
\end{proof}

\Needspace{10\baselineskip}
\section{Vanishing Donaldson invariants and\texorpdfstring{\\}{ }nonzero Seiberg--Witten invariants}\label{sec:torsionfamily}

In the projective example of \Cref{sec:support} two structures with the same determinant cancel at one real exponent. To obtain cancellation at every exponent with all determinants distinct, we make the fiber of an elliptic surface torsion. The boundary must still carry a real class nonzero on the cutting three-torus for the gluing formula to apply. We use two different two-tori in this boundary.

\begin{proof}[Proof of \Cref{torsionfamily}]
Let $P$ be an oriented pair of pants with oriented boundary circles $a,b,\lambda$, so $a+b+\lambda=0$ in homology. Filling the first two boundary tori of $S^1_f\times P$ along $f-3a$ and $f+3b$ gives the Seifert manifold $N=N_3$ of~\cite[\S7.1]{RR}. Using the same notation for the circles and their oriented homology classes, the presentation there gives
\[
 H_1(N;\Z)=\Z a\oplus(\Z/3)\lambda,\qquad f=3a.
\]
The oriented cores projecting positively to the free quotient are $a$ and $-b=a+\lambda$. The remaining boundary has basis $f,\lambda$. Since $\chi(N)=0$ and $H_2(N;\Z)$ is torsion free by duality, $H_2(N;\Z)=0$.

For even $q\geq6$ let $F$ be a regular fiber of the simply connected elliptic surface $E(q)$ with section and no multiple fibers. Put
\[
 W_q=E(q)\setminus\operatorname{int}(\nu F),\qquad Z=S^1_u\times N.
\]
In the product framing let $p_1,p_2$ be an oriented basis of $F$ and $\mu$ the positive normal meridian. We glue $W_q$ to $Z$ by
\begin{equation}\label{gluemap}
 (p_1,p_2,\mu)\longmapsto(u,\lambda,-f).
\end{equation}
The positive boundary bases $(p_1,p_2,-\mu)$ and $(u,f,\lambda)$ show that this map reverses orientation. Denote the resulting manifold by $X_q$. The fiber maps to the gray face $u\times\lambda$ in \Cref{fig:gluing}. Let $a^*\in H^1(N;\Z)$ take value one on $a$ and let $u^*$ be the positive generator from $S^1_u$. Since $\lambda$ is torsion and $f=3a$, the class $\varpi=u^*a^*$ on $Z$ vanishes on the gray face and evaluates to three on the hatched face $u\times f$.

\begin{figure}[htbp]
\centering
\includegraphics{torus-gluing.pdf}
\caption{The two filling slopes on $S^1_f\times P$ and the images of $p_1,p_2,-\mu$ in a fundamental cube of $\partial Z$. Opposite faces are identified.}
\label{fig:gluing}
\end{figure}

The meridian normally generates $\pi_1(W_q)$ since reattaching $\nu F$ gives the simply connected $E(q)$. The punctured section bounds it, so $\pi_1(W_q)=1$. In the presentation
\[
 \pi_1(N)=\langle a,b,\lambda,f\mid ab\lambda=1,\ f\text{ central},\ f=a^3=b^{-3}\rangle,
\]
the gluing sets $\lambda=f=1$ and kills the extra generator $u$ of the product. Thus $\pi_1(X_q)=\Z/3$ generated by $a$.

By the exact sequence of the pair and duality, $H_2(\partial W_q;\Z)\to H_2(W_q;\Z)$ is injective with torsion-free cokernel, since $H^1(W_q;\Z)=0$ and $H^2(W_q;\Z)$ is torsion free. Mayer--Vietoris then gives an injection
\[
 H_2(Z;\Z)=\Z[u\times a]\oplus(\Z/3)[u\times\lambda]
 \ \longrightarrow\ H_2(X_q;\Z)
\]
with torsion-free cokernel. Indeed the cokernel is an extension of a subgroup of $H_1(\partial W_q;\Z)$ by the preceding cokernel for $W_q$. Put
\[
 T_q=\PD[u\times a],\qquad R_q=\PD[u\times\lambda]\quad\text{in }H^2(X_q;\Z).
\]
Then $T_q$ is primitive modulo torsion, $T_q^2=0$ by a push-off in $N$, and $R_q$ has order three. Reflection of the first circle gives $\sigma(Z)=0$. Additivity of Euler characteristic and signature now gives
\[
 \chi(X_q)=12q,\qquad \sigma(X_q)=-8q,\qquad b^+(X_q)=2q-1.
\]
Hence $\chi_h(X_q)=q$ and $s_{X_q}=0$.

We compute with the integral relative classes in Taubes's gluing theorem~\cite[Theorems~2.5 and 2.7]{Taubes}. For several cuts the convolution in~\cite[Theorems~3.2 and 3.3]{Ni} sums over relative lifts of the determinant with fixed total class. Under Poincar\'e duality the maps on these classes are induced by inclusion. We write $[K][K']=[K+K']$ in the integral group ring of $H^2(X_q;\Z)$ and set
\[
 t=[T_q],\qquad r=[R_q],\qquad
 \mathscr P_{X_q}=\sum_{\s}\SW_{X_q}(\s)[K_{\s}].
\]
Here $r^3=1$. Passing to real exponents would set $r=1$ before we could distinguish the individual invariants.

The class $\varpi$ evaluates to three on $u\times f$ at all three cuts and extends to $X_q$ by surjectivity of $H^2(W_q;\Z)\to H^2(\partial W_q;\Z)$, since $H_1(W_q;\Z)=0$. On $W_q$ the admissible real classes form the connected complement of a codimension-three subspace. Deformation invariance therefore gives the elliptic complement series of~\cite[p.~445]{Taubes}. By \eqref{gluemap} its image is
\[
 (r-r^{-1})^{q-1}.
\]

For a cap $T^2\times D^2$ whose core has positive $\varpi$-area and variable $v$, the series is $C(v)=v/(1-v^2)$ in positive powers~\cite[p.~445]{Taubes}. To determine the series of $T^2\times P$ we first deform $\varpi$ linearly to a positive area class from $T^2$. It stays positive on the fiber at every boundary component. Now $\mathrm{SL}_2(\Z)$ acting on $T^2$ preserves this class. A nonzero component in $H_1(T^2;\Z)\otimes H_1(P;\Z)$ has infinite orbit under the elementary shears, all at the same pairing with $\varpi$. This contradicts finiteness below each pairing bound~\cite[pp.~444--445]{Taubes} for a class in the support. Only multiples of the fiber remain. Capping two holes by product disks retains the fiber and gives a single cap, so the series of $T^2\times P$ is $\pm C(v)^{-1}$.

In our fillings $v=t^3$ and the two positively oriented cores give $t,tr$. The three pieces and the elliptic complement thus give, up to the homology orientation,
\begin{equation}\label{seriesexample}
 \mathscr P_{X_q}=\pm(r-r^2)^{q-1}\frac{C(t)C(tr)}{C(t^3)}
               =\pm(r-r^2)^{q-1}(t^{-1}r-tr^2).
\end{equation}
The second equality follows on putting $y=t^2$ in
\[
 (1-y)(1-ry)(1-r^2y)=1-y^3+(y^2-y)(1+r+r^2).
\]
Indeed $r-r^2$ annihilates the last summand. All expansions take place in the Laurent series ring over $\Z[r]/(r^3-1)$ and the product is a polynomial in $t,t^{-1},r$.

Since $\pi_1(X_q)=\Z/3$, the universal coefficient theorem excludes two-torsion in $H^2(X_q;\Z)$. The determinant map on $\Spinc$ structures is therefore injective, so \eqref{seriesexample} gives the individual invariants. For even $q$ the identity $(r-r^2)^3=-3(r-r^2)$ gives, up to overall sign,
\[
 \mathscr P_{X_q}=(-3)^{(q-2)/2}\big(t^{-1}(r^2-1)+t(r-1)\big).
\]

The integral support is
\[
 B(X_q)=\{T_q,\ -T_q,\ T_q+R_q,\ -T_q-R_q\}.
\]
These determinants are distinct since $T_q$ has infinite order and $R_q$ has order three. At each of the real exponents $\pm\bar T_q$ the two coefficients sum to zero. By \Cref{support},
\[
 D_{X_q}^w\equiv0\quad\big(w\in H^2(X_q;\Z)\big),\qquad
 |\SW_{X_q}(\s)|=3^{q/2-1}\quad\big(K_{\s}\in B(X_q)\big).
\]
Since $c(X_q)=q$, there are only two integral sign orbits against the proposed lower bound $q/2$. In the Vandermonde determinant of~\cite[(8.5)--(8.6)]{MMP} the factor pairing $(T_q+R_q)-T_q$ with a surface vanishes for every surface, although $R_q\ne0$.
\end{proof}

\subsection*{AI Declaration}
The argument was developed with OpenAI's Codex under the direction of the author. The author takes full responsibility for the content.

\begingroup
\small
\pdfbookmark[1]{References}{bibliography}

\endgroup

\begin{thebibliography}{MMP99}
\bibitem[BF04]{BF}
S.~Bauer and M.~Furuta, A stable cohomotopy refinement of Seiberg--Witten invariants: I, \href{https://doi.org/10.1007/s00222-003-0288-5}{\emph{Invent. Math.}} \textbf{155} (2004), 1--19, \href{https://arxiv.org/abs/math/0204340}{arXiv:math/0204340}.

\bibitem[Br96]{Br}
R.~Brussee, The canonical class and the $C^\infty$ properties of K\"ahler surfaces, \href{https://nyjm.albany.edu/j/1996/2-7.pdf}{\emph{New York J. Math.}} \textbf{2} (1996), 103--146.

\bibitem[Don87]{Donaldson}
S.~K.~Donaldson, The orientation of Yang--Mills moduli spaces and $4$-manifold topology, \href{https://doi.org/10.4310/jdg/1214441485}{\emph{J. Differential Geom.}} \textbf{26} (1987), 397--428.

\bibitem[Fee00]{Feehan}
P.~M.~N.~Feehan, Generic metrics, irreducible rank-one $\mathrm{PU}(2)$ monopoles, and transversality, \href{https://doi.org/10.4310/cag.2000.v8.n5.a1}{\emph{Comm. Anal. Geom.}} \textbf{8} (2000), 905--967, \href{https://arxiv.org/abs/math/9809001}{arXiv:math/9809001}.

\bibitem[FL98a]{FLregular}
P.~M.~N.~Feehan and T.~G.~Leness, $\mathrm{PU}(2)$ monopoles, I: Regularity, Uhlenbeck compactness, and transversality, \href{https://doi.org/10.4310/jdg/1214461020}{\emph{J. Differential Geom.}} \textbf{49} (1998), 265--410, \href{https://arxiv.org/abs/dg-ga/9710032}{arXiv:dg-ga/9710032}.

\bibitem[FL98b]{FLsurvey}
P.~M.~N.~Feehan and T.~G.~Leness, $\mathrm{PU}(2)$ monopoles and relations between four-manifold invariants, \href{https://doi.org/10.1016/s0166-8641(97)00201-0}{\emph{Topology Appl.}} \textbf{88} (1998), 111--145, \href{https://arxiv.org/abs/dg-ga/9709022}{arXiv:dg-ga/9709022}.

\bibitem[FL01a]{FLlinksI}
P.~M.~N.~Feehan and T.~G.~Leness, $\mathrm{PU}(2)$ monopoles and links of top-level Seiberg--Witten moduli spaces, \href{https://doi.org/10.1515/crll.2001.069}{\emph{J. Reine Angew. Math.}} \textbf{538} (2001), 57--133, \href{https://arxiv.org/abs/math/0007190}{arXiv:math/0007190}.

\bibitem[FL01b]{FLlinksII}
P.~M.~N.~Feehan and T.~G.~Leness, $\mathrm{PU}(2)$ monopoles. II. Top-level Seiberg--Witten moduli spaces and Witten's conjecture in low degrees, \href{https://doi.org/10.1515/crll.2001.064}{\emph{J. Reine Angew. Math.}} \textbf{538} (2001), 135--212, \href{https://arxiv.org/abs/dg-ga/9712005}{arXiv:dg-ga/9712005}.

\bibitem[FL02]{FLone}
P.~M.~N.~Feehan and T.~G.~Leness, $\SO(3)$ monopoles, level-one Seiberg--Witten moduli spaces, and Witten's conjecture in low degrees, \href{https://doi.org/10.1016/s0166-8641(01)00233-4}{\emph{Topology Appl.}} \textbf{124} (2002), 221--326, \href{https://arxiv.org/abs/math/0106238}{arXiv:math/0106238}.

\bibitem[FL15]{FLexamples}
P.~M.~N.~Feehan and T.~G.~Leness, Witten's conjecture for many four-manifolds of simple type, \href{https://doi.org/10.4171/jems/521}{\emph{J. Eur. Math. Soc.}} \textbf{17} (2015), 899--923, \href{https://arxiv.org/abs/math/0609530}{arXiv:math/0609530}.

\bibitem[FL18]{FLbook}
P.~M.~N.~Feehan and T.~G.~Leness, An $\SO(3)$-monopole cobordism formula relating Donaldson and Seiberg--Witten invariants, \href{https://doi.org/10.1090/memo/1226}{\emph{Mem. Amer. Math. Soc.}} \textbf{256} (2018), no.~1226, \href{https://arxiv.org/abs/math/0203047}{arXiv:math/0203047}.

\bibitem[FL19a]{FLsc}
P.~M.~N.~Feehan and T.~G.~Leness, The $\SO(3)$ monopole cobordism and superconformal simple type, \href{https://doi.org/10.1016/j.aim.2019.106817}{\emph{Adv. Math.}} \textbf{356} (2019), 106817, \href{https://arxiv.org/abs/1408.5307}{arXiv:1408.5307}.

\bibitem[FL19b]{FLW}
P.~M.~N.~Feehan and T.~G.~Leness, Superconformal simple type and Witten's conjecture, \href{https://doi.org/10.1016/j.aim.2019.106821}{\emph{Adv. Math.}} \textbf{356} (2019), 106821, \href{https://arxiv.org/abs/1408.5085}{arXiv:1408.5085}.

\bibitem[FPS02]{FPS}
R.~Fintushel, J.~Park and R.~J.~Stern, Rational surfaces and symplectic $4$-manifolds with one basic class, \href{https://doi.org/10.2140/agt.2002.2.391}{\emph{Algebr. Geom. Topol.}} \textbf{2} (2002), 391--402, \href{https://arxiv.org/abs/math/0202195}{arXiv:math/0202195}.

\bibitem[FS97]{FS}
R.~Fintushel and R.~J.~Stern, Rational blowdowns of smooth $4$-manifolds, \href{https://doi.org/10.4310/jdg/1214459932}{\emph{J. Differential Geom.}} \textbf{46} (1997), 181--235, \href{https://arxiv.org/abs/alg-geom/9505018}{arXiv:alg-geom/9505018}.

\bibitem[GNY11]{GNY}
L.~G\"ottsche, H.~Nakajima and K.~Yoshioka, Donaldson \(=\) Seiberg--Witten from Mochizuki's formula and instanton counting, \href{https://doi.org/10.2977/prims/37}{\emph{Publ. Res. Inst. Math. Sci.}} \textbf{47} (2011), 307--359, \href{https://arxiv.org/abs/1001.5024}{arXiv:1001.5024}.

\bibitem[HLW26]{HLW}
S.~He, Z.~Li and J.~Wang, The Seiberg--Witten simple type conjecture, \href{https://arxiv.org/abs/2612.19395}{arXiv:2612.19395} (2026).

\bibitem[KM95]{KM}
P.~B.~Kronheimer and T.~S.~Mrowka, Embedded surfaces and the structure of Donaldson's polynomial invariants, \href{https://doi.org/10.4310/jdg/1214456482}{\emph{J. Differential Geom.}} \textbf{41} (1995), 573--734.

\bibitem[MMP99]{MMP}
M.~Mari\~no, G.~Moore and G.~Peradze, Superconformal invariance and the geography of four-manifolds, \href{https://doi.org/10.1007/s002200050694}{\emph{Comm. Math. Phys.}} \textbf{205} (1999), 691--735, \href{https://arxiv.org/abs/hep-th/9812055}{arXiv:hep-th/9812055}.

\bibitem[Mu00]{Munoz}
V.~Mu\~noz, Basic classes for four-manifolds not of simple type, \href{https://doi.org/10.4310/cag.2000.v8.n3.a9}{\emph{Comm. Anal. Geom.}} \textbf{8} (2000), 653--670, \href{https://arxiv.org/abs/math/9811089}{arXiv:math/9811089}.

\bibitem[Ni17]{Ni}
Y.~Ni, Fintushel--Stern knot surgery in torus bundles, \href{https://doi.org/10.1112/topo.12002}{\emph{J. Topol.}} \textbf{10} (2017), 164--177, \href{https://arxiv.org/abs/1510.07715}{arXiv:1510.07715}.

\bibitem[OS00]{OS}
P.~Ozsv\'ath and Z.~Szab\'o, Higher type adjunction inequalities in Seiberg--Witten theory, \href{https://doi.org/10.4310/jdg/1090341259}{\emph{J. Differential Geom.}} \textbf{55} (2000), 385--440, \href{https://arxiv.org/abs/math/0005268}{arXiv:math/0005268}.

\bibitem[PT95]{PT}
V.~Pidstrigach and A.~Tyurin, Localisation of the Donaldson's invariants along Seiberg--Witten classes, \href{https://arxiv.org/abs/dg-ga/9507004}{arXiv:dg-ga/9507004} (1995).

\bibitem[RR17]{RR}
J.~Rasmussen and S.~D.~Rasmussen, Floer simple manifolds and L-space intervals, \href{https://doi.org/10.1016/j.aim.2017.10.014}{\emph{Adv. Math.}} \textbf{322} (2017), 738--805, \href{https://arxiv.org/abs/1508.05900}{arXiv:1508.05900}.

\bibitem[Rot64]{Rota}
G.-C.~Rota, On the foundations of combinatorial theory. I. Theory of M\"obius functions, \href{https://doi.org/10.1007/bf00531932}{\emph{Z. Wahrscheinlichkeitstheorie verw. Geb.}} \textbf{2} (1964), 340--368.

\bibitem[Sma65]{Smale}
S.~Smale, An infinite dimensional version of Sard's theorem, \href{https://doi.org/10.2307/2373250}{\emph{Amer. J. Math.}} \textbf{87} (1965), 861--866.

\bibitem[Tau01]{Taubes}
C.~H.~Taubes, The Seiberg--Witten invariants and $4$-manifolds with essential tori, \href{https://doi.org/10.2140/gt.2001.5.441}{\emph{Geom. Topol.}} \textbf{5} (2001), 441--519, \href{https://arxiv.org/abs/math/0105209}{arXiv:math/0105209}.

\bibitem[Uhl82]{Uhlenbeck}
K.~K.~Uhlenbeck, Connections with $L^p$ bounds on curvature, \href{https://doi.org/10.1007/bf01947069}{\emph{Comm. Math. Phys.}} \textbf{83} (1982), 31--42.

\bibitem[Weh04]{Wehrheim}
K.~Wehrheim, \href{https://doi.org/10.4171/004}{\emph{Uhlenbeck Compactness}}, EMS Series of Lectures in Mathematics, European Mathematical Society, Z\"urich, 2004.

\bibitem[Wit94]{W}
E.~Witten, Monopoles and four-manifolds, \href{https://doi.org/10.4310/mrl.1994.v1.n6.a13}{\emph{Math. Res. Lett.}} \textbf{1} (1994), 769--796, \href{https://arxiv.org/abs/hep-th/9411102}{arXiv:hep-th/9411102}.

\bibitem[Yas19]{Yasui}
K.~Yasui, Geometrically simply connected $4$-manifolds and stable cohomotopy Seiberg--Witten invariants, \href{https://doi.org/10.2140/gt.2019.23.2685}{\emph{Geom. Topol.}} \textbf{23} (2019), 2685--2697, \href{https://arxiv.org/abs/1807.11453}{arXiv:1807.11453}.
\end{thebibliography}
\end{document}